\documentclass[11pt,a4paper]{article}
\usepackage{standalone}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=6.5in,vmargin=28.5mm,hcentering]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{booktabs,needspace}
\usepackage{algorithm}
\usepackage[noend]{algpseudocode}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{26,64,108}
\usepackage[colorlinks,linkcolor=linkblue,citecolor=black,urlcolor=linkblue]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{maintheorem}{\hyperref[thm:main]{Theorem~\ref*{thm:main}}}
\newcommand{\U}{\mathcal U}
\newcommand{\one}{\mathbf{1}}
\hypersetup{pdfkeywords={Multi-unit auctions, truthfulness, welfare maximization, approximation schemes},
  pdfauthor={Tingyi Lin, Jie Liu, Yichen Shi, Hongrui Xie},
  pdftitle={The Cost of Accuracy in Truthful Multi-Unit Auctions}}

\begin{document}

\title{\vspace*{72pt}The Cost of Accuracy in Truthful Multi-Unit Auctions}
\author{%
  \Large Tingyi Lin\thanks{Tropic Research Institute and UIUC.
    \texttt{tingyi3 [at] illinois [dot] edu}}
  \and
  \Large Jie Liu\thanks{Wuhan University.
    \texttt{liujie0057 [at] whu [dot] edu [dot] cn}}
  \and
  \Large Yichen Shi\thanks{Zhongnan University of Economics and Law.
    \texttt{shiyichen [at] stu [dot] zuel [dot] edu [dot] cn}}
  \and
  \Large Hongrui Xie\thanks{Marshall School of Business, University of Southern California.
    \texttt{hongruix [at] usc [dot] edu}}}
\date{}
\maketitle

\vspace{26pt}
\begin{abstract}
Do multi-unit auctions admit a \emph{fully polynomial-time
approximation scheme} (FPTAS) that is deterministic and
\emph{truthful}? In a truthful auction, reporting one's true
values maximizes utility (value less payment) whatever the
others report. Dobzinski and Nisan~\cite{dn10} left this
question open. We show that the answer is no unless
\(\mathrm P=\mathrm{NP}\).

Each of \(n\ge2\) bidders lists the quantities at which her
value for identical units rises. We call these increases steps.
They may occur at any quantity.
Welfare is the sum of values for the allocated shares.
Fix any constant \(a>0\) and allow a loss of at most a fraction
\(a/n\) of optimal welfare. Running a deterministic truthful
auction is then equivalent, up to polynomial overhead, to
maximizing welfare exactly. When the guarantee forces service
to everyone, the \emph{cutoff} above which one bidder wins all the
units equals the exact maximum of a weighted sum of values
over allocations serving everyone. We estimate the weights
from allocations alone.

For any fixed \(\tau>0\), guaranteeing \(1-n^{-\tau}\) of optimal
welfare for all \(n\) in polynomial time with a deterministic
truthful auction would imply \(\mathrm P=\mathrm{NP}\), even with
at most three steps per bidder. Dobzinski and Dughmi~\cite{dd13}
give a randomized FPTAS in which truthful bidding maximizes
expected utility. When lists can have steps at any quantities,
the Exponential Time Hypothesis implies that the optimal
exponent of the input length for deterministic truthful auctions
grows linearly with the smaller of the number of bidders and
the inverse of the allowed loss.
\end{abstract}

\section{Introduction}\label{sec:introduction}

Alice, Bob, and Carol bid for seven identical units. Each values
one unit at \textdollar{}100. Alice gains another \textdollar{}6 at three units,
Bob gains \textdollar{}5 at three, and Carol gains \textdollar{}10 at five.
These are the only increases. Give each bidder one unit. Splitting
the four remaining units equally between Alice and Bob gives a
total value of \textdollar{}311. Giving all four to Carol gives \textdollar{}310.
The optimum, the largest total value any division can achieve,
is \textdollar{}311. Both divisions give over \(99\%\) of it.
In a truthful auction, each bidder maximizes her utility
(her value less her payment) by reporting her true values,
whatever the others report. If a deterministic truthful auction
need only guarantee \(99\%\), must its choices on other bids
reveal that extra dollar?

Each of \(n\) bidders values zero units at zero and lists each
\emph{step} at which her value rises, giving the quantity and
new rational value in binary. Units may go unsold.

Welfare is the sum of values for the allocated shares. Let
\(\varepsilon\) be the fraction of optimal welfare the auction
may lose. For each fixed \(0<\varepsilon<1\), Dobzinski and
Nisan~\cite[Theorem~3.5]{dn10} give a deterministic truthful
auction running in polynomial time.

Their auction is \emph{maximal in range} (MIR). It fixes a set
of allocations, its \emph{range}, before seeing the bids and
maximizes reported welfare over that set. Discussing a
fully polynomial-time approximation scheme (FPTAS),
they write~\cite[p.~88]{dn10}, \textquotedblleft our lower
bounds suggest that obtaining FPTAS is impossible (if one
can prove that all mechanisms that give a good approximation
ratio must be MIR).\textquotedblright

They left the question open. Can one deterministic truthful
auction guarantee a \(1-\varepsilon\) share of optimal welfare
in time polynomial in the input length and \(1/\varepsilon\),
including payments?

\subsection{Our Results}\label{sec:results}

No, unless \(\mathrm P=\mathrm{NP}\). Even if Carol gets five units,
the \emph{allocation rule} mapping bids to quantities reveals the
extra dollar through its choices on other bids.

\smallskip
\begingroup
\setlength{\fboxrule}{.55pt}
\setlength{\fboxsep}{8pt}
\noindent\fbox{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\begin{maintheorem}[\textbf{Main Theorem, informal}]
Fix any constant \(a>0\). For \(n\ge2\) bidders with explicit
lists allowing steps at any quantity, let \(0\le\varepsilon<1\)
be rational with {\boldmath\(n\varepsilon\le a\)}. Running a
deterministic truthful auction with loss at most \(\varepsilon\)
is equivalent, up to polynomial overhead, to maximizing welfare
exactly. To recover an optimum, we keep \(n,\varepsilon\) fixed
and ask only whether bidder \(1\) wins all the units.
\end{maintheorem}
\end{minipage}}\par
\endgroup\vspace{4pt}

\smallskip
\noindent
How do these yes-or-no answers reveal the best division of
\(C\) units? Suppose first that \(\varepsilon<1/n\). We give the
auction \(C+n\) units, shift every step up by one unit, and add
a large \emph{base value} for the first unit, so that leaving
anyone out would violate the guarantee. In our example the base
value is \textdollar{}100, and the extra gains, or \emph{bonuses},
are \textdollar{}6, \textdollar{}5 and \textdollar{}10. Let Alice
be bidder \(1\). By Theorem~\ref{thm:cutoff}, the cutoff above
which she wins all seven units equals the largest weighted sum of
values over divisions serving everyone. We measure the weights
first, then rescale the bonuses to cancel them. For larger losses
we merge the lists into \(k\ge2\) groups with \(k\varepsilon<1\)
and run the same steps on \(k\) \emph{active} bidders, while the
others submit empty lists worth zero at every quantity. The
converse uses Vickrey--Clarke--Groves payments~\cite{nisan07}.

To solve knapsack, we give each item its own bidder with a single
step. The base value and the bid for all the units add at most two
more. For \(k\) items and any fixed \(\tau>0\), polynomially many
further bidders with empty lists make \(n^{-\tau}<1/k\). So even
with three steps, a deterministic truthful auction that guarantees
\(1-n^{-\tau}\) of optimal welfare for all \(n\ge2\) in polynomial
time would imply \(\mathrm P=\mathrm{NP}\) (Corollary~\ref{cor:three}).

On \emph{unrestricted lists}, steps can occur anywhere.
Table~\ref{tab:time} uses instance length \(N\) in bits,
or \(M\) including \(\varepsilon\). The last row assumes the
Exponential Time Hypothesis (ETH) as \(\min\{n,1/\varepsilon\}\)
grows.

\begin{table}[H]
\centering\small
\caption{Time for loss \(0<\varepsilon<1\) on unrestricted lists.}\label{tab:time}
\medskip
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Incentive requirement & Running time & Source\\
\midrule
None & \(\operatorname{poly}(M,1/\varepsilon)\) & \cite{lawler79}\\
Randomized, truthful in expectation & \(\operatorname{poly}(M,1/\varepsilon)\) & \cite{dd13}\\
Deterministic and truthful & \(N^{\Theta(\min\{n,1/\varepsilon\})}\) under ETH
  & \textbf{Corollary~\ref{thm:exponent}} and~\cite{dn10}\\
\bottomrule
\end{tabular*}
\par\smallskip
\begin{minipage}{\linewidth}
In the randomized row, truthful bidding maximizes expected
utility. Welfare and time are also in expectation.
\end{minipage}
\end{table}

\noindent
Unrestricted lists admit a truthful-in-expectation FPTAS.
A deterministic truthful FPTAS would imply \(\mathrm P=\mathrm{NP}\)
(Corollary~\ref{cor:three}). Such a scheme exists with one
step per bidder~\cite{bkv05} or with access to lists by rank
in a \emph{single-crossing} order~\cite{bdr23}. Each gain from
extra units is nondecreasing in that order. On unrestricted
lists, any fixed accuracy takes polynomial time~\cite{dn10}.

The ETH bound holds even for a separate auction for each
\(n,\varepsilon\). For instance, loss \(1/\lceil\log_2 n\rceil\)
costs \(N^{\Theta(\log n)}\) time. Under ETH, no deterministic
truthful auction running in polynomial time on unrestricted
lists can guarantee a loss tending to zero with \(n\), however
slowly.

On unrestricted lists we can recover the optimum for all
\(n\) bidders even at loss \(1/n\). For \(n\ge3\), merge
two lists and use \(n-1\) active bidders. The merged list
records the best way to divide each quantity between the two.
More generally, groups of bounded size suffice for any fixed
multiple of \(1/n\).

Allowing a larger loss lets the auction run faster but makes an
optimum harder to recover from it. Under ETH we can say by how
much. The exponent of the auction's running time is of order
\(\min\{n,1/\varepsilon\}\) by Table~\ref{tab:time}. The overhead
of recovery counts the calls, their length and the work outside
them. Its exponent is of order \(\max\{1,n\varepsilon\}\) when
every call uses the same \(n\) and \(\varepsilon\)
(Section~\ref{sec:merge} and Corollary~\ref{cor:overhead}). The
overhead is thus polynomial exactly when \(n\varepsilon\) stays
bounded, as Theorem~\ref{thm:main} assumes. The two exponents
always multiply to order \(n\), the exponent of exact optimization.

Merging can create steps at new quantities. On a family with three
quantities per bidder fixed in advance, an auction comparing \(2n\)
fixed allocations attains loss \(1/n\), while any smaller loss lets
us solve knapsack exactly (Appendix~\ref{sec:sharp}).

The gap between the last two rows of Table~\ref{tab:time} also
appears in other packing problems. Suppose we choose a most valuable
set of items and every subset of a feasible set is feasible. If this
\emph{binary packing} problem has an FPTAS but is NP-hard to solve
exactly, we can build from it an auction that has a
truthful-in-expectation FPTAS but no deterministic truthful one
unless \(\mathrm P=\mathrm{NP}\) (Theorem~\ref{thm:packing}).

\subsection{Bypassing the MIR Question}\label{sec:unexpected}

With one step per bidder, choosing whom to serve is the knapsack
problem. The quantity at the step is the item size, the value
is the profit, and the supply is the capacity. Briest, Krysta,
and V\"ocking~\cite[p.~39]{bkv05} give a deterministic truthful
FPTAS for this case. With several steps we can take one item per
step, using its total value as profit, and pack at most one item
per bidder. Ignoring incentives, Lawler's FPTAS for multiple-choice
knapsack~\cite[p.~339]{lawler79} still applies.

Dobzinski and Nisan~\cite[Proposition~4.3]{dn10} rule out a
polynomial-time MIR algorithm with a guarantee better than
\(1-1/n\) unless \(\mathrm P=\mathrm{NP}\). To see why, take
any division of the entire supply giving everyone
at least one unit. Let each bidder value her share or more at
one and any smaller quantity at zero. Any other division loses
at least \(1/n\) of the welfare. If all such one-step bids are
allowed, a better guarantee forces the range to contain every
such division.

Dobzinski and Nisan suggested extending their lower bound by
showing that a sufficiently good guarantee forces a truthful
auction to be MIR. They later gave two-bidder counterexamples
with welfare arbitrarily close to optimal~\cite[Section~1]{dn15}.
Our reduction uses only the cutoff above which one bidder
wins the full supply. In the opening example, the auction may
forgo the extra dollar. Yet because the initial bids force it
to serve everyone, Alice's cutoff reveals an exact weighted
optimum. Observing whether Alice wins all seven units suffices.

\Needspace{10\baselineskip}
\paragraph{Direct hardness.}
In combinatorial auctions, the bundles a bidder can obtain
and their prices form her \emph{menu}. Dobzinski's direct
hardness argument~\cite[Section~1.2]{dob11} finds a large
structured part of a menu on which maximizing utility requires
exponentially many queries, each asking the value of one bundle. For succinctly described
valuations, Dobzinski and Vondr\'ak~\cite[Section~2]{dv12}
encode satisfying assignments in such a menu using a random
projection. Here a bidder can list her values at just three
quantities. We compare the bid at which she wins everything
across different reports of the other bidders. The difficulty
lies in computing that cutoff.

\subsection{Alice's Bid for All Seven Units}\label{sec:cutoff}

Suppose a deterministic truthful auction guarantees \(99\%\)
for three bidders. Fix in advance the quantities at which values
may rise. These are one, three, and seven for Alice and Bob,
and one, five, and seven for Carol. Change only Alice's bid
for all seven units. At \textdollar{}106 she gets fewer than seven. Leaving anyone
empty-handed would violate the guarantee, since even the two
highest values sum to only \textdollar{}216. A sufficiently high
bid must win all seven. With Bob's and Carol's bids fixed,
each quantity Alice can obtain has a fixed price, since she
would always prefer the cheaper of two ways to get it. Her
best utility from fewer than seven units stays fixed. There
is a cutoff above which she gets all seven and below
which she does not. Ties can go either way.

Alice's base value is \textdollar{}100, her bonus is \textdollar{}6, and her initial
bid for seven is \textdollar{}106. Raising it adds a third step.

We show that Alice's cutoff equals the largest \emph{weighted
welfare} among allocations giving everyone at least one unit.
Number Alice, Bob, and Carol in that order. We count Alice's
value in full and multiply Bob's and Carol's values by positive
weights \(b_2\) and \(b_3\), respectively. For this auction and
these public quantities, the same weights work for all base
values and bonuses for which leaving anyone empty-handed would
violate the guarantee.

Theorem~\ref{thm:cutoff} gives this formula for any number of
steps and any guarantee above \(1-1/n\) when there are more
units than bidders.

\begin{table}[ht]
\centering
\caption{Each row starts with all bidders valuing any positive quantity at \textdollar{}100.}\label{tab:cutoff}
\medskip
\begin{tabular}{@{}lc@{}}
\toprule
Change in the bids (dollars) & Increase in Alice's cutoff (dollars)\\
\midrule
Raise Bob's base value to \(101\) & \(b_2\)\\
Raise Carol's base value to \(101\) & \(b_3\)\\
Give Alice, Bob, and Carol bonuses of \(6\), \(5\), and \(10\)
  & \(\max\{6+5b_2,10b_3\}\)\\
\bottomrule
\end{tabular}
\end{table}

In Table~\ref{tab:cutoff} the first two changes isolate the
weights. The last row compares the bonuses Alice and Bob earn
together with the bonus Carol earns alone.

With unit weights the last increase of \textdollar{}11 reveals the
optimum of \textdollar{}311 even if Carol gets five units. For other
weights, dividing Bob's bonus by \(b_2\) and Carol's by \(b_3\) would
restore the same \textdollar{}11 increase. We can raise the common base
value in both cases to ensure that everyone gets a unit.

The weights may be irrational. We estimate each cutoff by binary
search, asking only whether Alice gets all seven units. At a tie
either answer keeps the cutoff in the interval. In
Appendix~\ref{app:example} we change the bonuses so that a
one percent increase in Carol's weight reverses the choice.

\subsection{Idea of the Proof}\label{sec:idea}

\paragraph{Why are the weights fixed?}
Define Bob's cutoff as we did Alice's. While everyone must get
a unit, raising Alice's base value by a dollar raises her cutoff
by a dollar. How does Bob's cutoff change?

Compare two nearby sets of bids that differ only in Alice's and
Bob's reports. Their cutoffs cannot move in opposite directions.
If they did, we could pick a bid for seven between Alice's two
cutoffs and another between Bob's. From one starting point we
could reach these bids with Alice winning all seven. From the
other we could make Bob win at the same reports. The difficulty
is to keep Carol from taking any units in either comparison.
Lemma~\ref{lem:order} does this by changing Alice's and Bob's
reports in both orders. The two-bidder comparison of Lin,
Shi, and Xie~\cite[Lemma~2]{lsx26} ends with both bidders
valuing only the full supply. With Carol present, erasing the two bids for
smaller quantities would destroy the requirement that everyone
get positive value. We choose common lower values for smaller
quantities that still force service to everyone at the lower
bids. From each starting point we then reach the same final
reports while preserving a different winner.

Hold Carol's report and all bonuses fixed. Vary Alice's and
Bob's base values \(t_1,t_2\) in intervals where everyone must
still get a unit. Write Alice's cutoff as \(t_1+F(t_2)\) and
Bob's as \(t_2+G(t_1)\). Here \(F\) is the part of Alice's
cutoff that depends only on Bob's base value, and \(G\) plays
the same role for Bob. Compare a rise in \(t_1\) with a fall
in \(t_2\). If the two
cutoffs implied different exchange rates, a trade between them
would move the cutoffs in opposite directions.
Lemma~\ref{lem:affine} makes this precise by subdividing the
intervals and averaging over all pairs of pieces. The average
slopes of \(F\) and \(G\) must be reciprocals. We can vary
either interval while keeping the other fixed, so each slope
is constant.

Could the exchange rate depend on Carol's base value? Each
cutoff is affine in each base value separately. The two
reciprocal slopes are therefore both affine in Carol's base
value. Their product is always one, so neither can vary.

\paragraph{Which bonuses count?}
Suppose the auction gives Carol fewer than five units. We can
erase her bonus without changing her cutoff. Her assigned
quantity retains its value and no other quantity becomes more
attractive. The comparison between bidders transfers this
conclusion to Alice's cutoff. We can now ask what happens with
only Alice's and Bob's bonuses left. These fit together.
To see how much they contribute, first give Alice and Bob
equal bonuses. We choose base values that force the auction
to award both bonuses. We then move part of each bonus into
the bidder's base value. Her value for the quantity she receives
stays fixed, and so does her cutoff.
This is how we learn that a dollar of bonus contributes as
much as a dollar of base value whenever the bonuses fit.

Now give Alice several bonuses. To value a proposed division,
combine the bonuses she earns into a single increase where she
first earns their total. To bound the cutoff from above, erase
only the increases above her current share and look again at
the new allocation. Section~\ref{sec:bonuses} uses these two
comparisons to handle arbitrary lists.

\paragraph{How accurately must we measure the cutoffs?}
In the knapsack reduction of Section~\ref{sec:three},
we divide each profit by the corresponding estimated weight.
Since the profits are integers, an error of less than half a
unit in the optimum suffices. Section~\ref{sec:reduction} shows
that we can achieve this precision in polynomially many calls
even when the profits are large. By putting the index of each
step in the low digits of its profit we can also read off
one optimal allocation.

\paragraph{How many bidders do we need?}
Take the largest \(k\le n\) with \(k\varepsilon<1\).
Divide the \(n\) bidders evenly into \(k\) groups. For each
group, try one step or zero per member and record a best
division at each step of the merged list. If \(k\ge2\), each
group becomes one active bidder. If \(k=1\), the list already
gives an optimum. When \(n\varepsilon\) is bounded, so is
the size of each group.

For the time lower bound we divide the knapsack items as
evenly as possible among the \(k\) active bidders.
Each bidder lists her possible subset sums as extra quantities.
With profits equal to sizes, the cutoff tells us whether a
subset fills the capacity. Each list has at most one entry
per subset of its bidder's items. Section~\ref{sec:accuracy} uses
this bound to show why the exponent grows linearly in \(k\).

\subsection{Limits of Existing Arguments and Related Literature}\label{sec:limits}

\paragraph{Two bidders.}
Suppose a truthful auction beats half the optimum for arbitrary
nondecreasing values and multiplying all bids by the same positive
factor preserves the allocation. For three or more units,
Dobzinski and Nisan~\cite[Section~5]{dn15} obtain a weighted
welfare rule when both bidders value one unit at zero.
We allow rescaling to change the allocation. We first compare
cutoffs at positive base values and then extend the formula
to zero base values in Appendix~\ref{app:zero}.

Lin, Shi, and Xie~\cite[Section~1.5 and Theorem~1]{lsx26} compare
cutoffs without the scaling condition. To beat half the optimum,
a deterministic truthful auction that queries individual values
must read both bidders' entire tables in the worst case.
With two explicit lists, we can try one step or zero for
each bidder. Trying all pairs gives an exact polynomial-time
algorithm. The hardness in Corollary~\ref{cor:three}
requires a growing number of bidders. We must show that the same
weights work as the other bidders' reports vary.

\paragraph{Restrictions on values.}
Babaioff, Dobzinski, and Ron~\cite[Definition~2.1 and
Theorem~3.3]{bdr23} give a deterministic truthful FPTAS when
each bidder's possible lists at fixed quantities admit a
single-crossing order and the auction can query any list
by its rank. In our example Alice could raise her
base value from \textdollar{}100 to \textdollar{}101 and lower her bonus from
\textdollar{}6 to \textdollar{}2. Neither ordering of the two lists works.
Our proof uses the third step to vary the bid for the full
supply independently.

\paragraph{Randomization.}
A \emph{universally truthful} auction draws a deterministic
truthful auction before seeing the bids. For each fixed
\(\varepsilon>0\), V\"ocking~\cite[p.~4]{voecking19} gives such
an auction with polynomial expected running time and expected
welfare at least \(1-\varepsilon\) times the optimum.
Dobzinski and Dughmi~\cite[Theorem~3.20]{dd13} allow each
bidder to maximize her expected utility by telling the truth.
Their FPTAS guarantees expected welfare and uses value queries,
each answered by binary search on an explicit list. Dughmi
and Roughgarden~\cite[p.~328]{dr14} also give a reduction for
explicit lists.

The communication lower bound of Dobzinski and
Dughmi~\cite[Theorem~4.1]{dd13} concerns a two-bidder variant
in which any nonempty allocation must split the entire supply
between both bidders. This rules out the very event we use
to measure a cutoff.

\section{Model}\label{sec:model}

The auctioneer announces the supply. Each bidder privately knows
her value for each quantity and reports a list of steps. The
auctioneer uses the lists to assign units and charge payments.
Each bidder earns her value for her share less her payment.
We ask how accurately a deterministic auction can approximate
welfare when no bidder can gain by changing her report.

\paragraph{Bids and allocations.}
There are \(m\) identical units and \(n\) bidders, indexed by
\([n]=\{1,\ldots,n\}\). Bidder \(i\)'s value
\(v_i(q)\) is nondecreasing in the integer quantity \(0\le q\le m\),
with \(v_i(0)=0\). Her list gives \((q,v_i(q))\) at each strict
increase. Dobzinski and Nisan~\cite[pp.~85, 89]{dn10} call
such bids \emph{\(k\)-minded}, where their \(k\) bounds the
number of steps. We use \(k\) for the number of active bidders.
The instance length \(N\) counts the bits in the supply,
lists and any public restrictions on step quantities. Write \(M\)
for \(N\) plus the bit length of the rational loss bound
\(\varepsilon\). We write integers in binary and a rational amount
as a numerator and a positive denominator. We use arbitrarily small
rational changes to compare bids. The reduction for Theorem~\ref{thm:main} uses only amounts
of polynomial bit length.

Write \(\mathbf q=(q_1,\ldots,q_n)\) for an allocation, where
\(q_i\) is bidder \(i\)'s quantity. It is feasible if all
quantities are nonnegative integers summing to at most \(m\).
At a profile of reports \(v=(v_1,\ldots,v_n)\), the auction selects a
feasible allocation \(\mathbf q(v)\). Bidder \(i\) receives
\(q_i(v)\) units and pays \(p_i(v)\). Write \(W(v)\) for the maximum of
\(\sum_i v_i(q_i)\) over feasible \(\mathbf q\). A loss bound
\(0\le\varepsilon<1\) means a welfare guarantee
\(\alpha=1-\varepsilon\), that is,
\(\sum_i v_i(q_i(v))\ge\alpha W(v)\) on every input.
For each rational \(0<\varepsilon<1\), an FPTAS achieves
this guarantee and computes both allocation and payments in
time polynomial in \(M\) and \(1/\varepsilon\).

\paragraph{Truthfulness.}
Fix the other bidders' reports \(v_{-i}\). Truthfulness requires
that reporting \(v_i\) maximize bidder \(i\)'s utility, her
value for the quantity she gets less her payment, over all her
allowed reports. By the \textbf{taxation principle}~\cite[Proposition~1.27]{nisan07},
all reports yielding the same quantity \(q\) have the same
price \(\pi_i(q)\). Thus \(p_i(v)=\pi_i(q_i(v))\), and bidder
\(i\) receives a quantity maximizing \(v_i(q)-\pi_i(q)\) over
the quantities she can obtain. By \textbf{weak
monotonicity}~\cite[Lemma~1]{bclmns06}, if changing her report to \(v_i'\) changes her
quantity from \(q\) to \(q'\), then
\begingroup\boldmath
\begin{equation}\label{eq:wm}
   (v_i'-v_i)(q')\ \ge\ (v_i'-v_i)(q).
\end{equation}
\endgroup
Both properties also hold when only some reports are admissible.
We allow any deterministic choice among tied outcomes consistent
with truthfulness.

\paragraph{Three public quantities.}
Take \(n\ge2\) active bidders and \(m=n+C\) units. After
one unit per bidder, \(C\ge1\) units remain. Bidder \(i\)
needs \(d_i\) more units to earn her bonus, \(1\le d_i\le C\).
The integer \(C\) and vector of integer demands \(d=(d_1,\ldots,d_n)\)
are public. Our hardness results also cover private quantities,
since an auction that elicits them must handle these inputs too.
In the opening example \(C=4\) and \(d=(2,2,4)\). Bidder \(i\)
reports three rational amounts, her base value \(t_i>0\),
bonus \(x_i\ge0\) and bid \(z_i\ge t_i+x_i\) for all \(m\) units.
These give
\begin{equation}\label{eq:domain}
 v_i(q)=
 \begin{cases}
  0       & q=0,\\
  t_i     & 1\le q<1+d_i,\\
  t_i+x_i & 1+d_i\le q<m,\\
  z_i     & q=m .
 \end{cases}
\end{equation}
Adjacent amounts
may coincide. Each bidder can earn her bonus while leaving
one unit for everyone else, since \(d_i\le C\). Varying
\(z_i\) independently lets us measure a cutoff for each bidder.
Section~\ref{sec:options} shows how the cutoff formula of
Theorem~\ref{thm:cutoff} can fail when only one bidder has this
freedom.

\paragraph{Arbitrary lists.}
Keep \(m=n+C\) with \(n\ge2\) and \(C\ge1\). For each bidder
\(j\), fix a public set \(R_j\subseteq\{2,\ldots,m-1\}\).
Steps are allowed at \(1\), at quantities in \(R_j\) and at
\(m\). Lists are unrestricted when every \(R_j\) contains
every intermediate quantity. We allow \(t_j=v_j(1)\) to be
zero. Requiring positive base values and taking
\(R_j=\{1+d_j\}\) gives~\eqref{eq:domain}.

Keep \(z_j=v_j(m)\). Bidder \(j\)'s \emph{bonus schedule}
\(h_j(q)=v_j(q)-t_j\) gives her cumulative gain above the
base value at each quantity \(1\le q\le m\). Thus
\(h_j(1)=0\), and \(h_j\) may increase even at \(m\).
In the opening example Alice's schedule is zero at one and
two units and six dollars at every larger quantity.
Collect the base values in \(t=(t_j)_{j\in[n]}\) and the bonus
schedules in \(h=(h_j)_{j\in[n]}\). Together they describe
the report profile \(v=(t,h)\).
Let \(\mathcal A_+\) be the set of feasible allocations giving
everyone at least one unit. Write \(W_{-j}(v)\) for optimal
welfare after removing \(j\) and keeping all \(m\) units.
For \(1-1/n<\alpha\le1\), let \(\U\) denote the reports at
which omitting any bidder violates the guarantee. Thus
\begin{equation}\label{eq:essential}
 \U=\{v:\ \alpha W(v)>\max_{j\in[n]}W_{-j}(v)\}.
\end{equation}
At \(v\in\U\), any allocation meeting the guarantee gives
everyone positive value. Otherwise removing a bidder
who gets zero value leaves welfare unchanged. These strict
inequalities persist under small admissible changes in bids
because the set of allocations is finite.

\begin{table}[H]
\centering\small
\textbf{Notation used across sections}\par\smallskip
\renewcommand{\arraystretch}{1.08}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Symbol & Meaning & Section\\
\midrule
\(n,k\) & Total and active bidders, respectively & \ref{sec:results}, \ref{sec:exponent}\\
\(m,C\) & Auction supply and units left after the initial allocation & \ref{sec:model}, \ref{sec:encode}\\
\(N,M\) & Instance length in bits without and with the loss bound & \ref{sec:model}\\
\(\varepsilon,\alpha\) & Allowed fraction lost and guaranteed fraction retained & \ref{sec:model}\\
\(\mathbf q,q_i(v)\) & A feasible allocation and bidder \(i\)'s assigned quantity at \(v\) & \ref{sec:model}\\
\(p_i(v),\pi_i(q)\) & Payment at \(v\) and price of quantity \(q\) at fixed other bids & \ref{sec:model}\\
\(v_j,t_j,z_j\) & Value function, base value and bid for the full supply & \ref{sec:model}\\
\(d_j,x_j,h_j\) & Extra demand, single bonus and general bonus schedule & \ref{sec:model}\\
\(R_j,\mathcal A_+\) & Allowed intermediate quantities and allocations serving all & \ref{sec:model}\\
\(W,W_{-j}\) & Optimal welfare with everyone eligible and with \(j\) removed & \ref{sec:model}\\
\(\U\) & Reports at which the guarantee forces positive value for all & \ref{sec:model}\\
\(X_i,b_{ij}\) & Cutoff for \(i\) to win all units and weight on \(j\)'s value in it & \ref{sec:measure}--\ref{sec:structure}\\
\bottomrule
\end{tabular*}
\end{table}

\Needspace{14\baselineskip}
\section{What One Bid Reveals}\label{sec:main}

An exact optimizer returns both the maximum welfare and an
allocation attaining it. We measure the overhead of a reduction
by the number of calls, the length of the longest query and the
time spent outside the calls. We count these costs in terms
of \(M\), including the encoding of the loss bound.

\begin{theorem}[\textbf{Exact optimization and truthful approximation}]\label{thm:main}
Fix any constant \(a>0\). On unrestricted explicit lists with
\(n\ge2\) bidders, let the rational loss bound \(0\le\varepsilon<1\) satisfy
{\boldmath\(n\varepsilon\le a\)}. The following tasks reduce
to each other with polynomial overhead in \(M\).
\begin{enumerate}
\item Maximize welfare exactly.
\item Implement a deterministic truthful auction guaranteeing
\(1-\varepsilon\) of optimal welfare.
\end{enumerate}
The degree may depend on \(a\). Given any such auction, we can
solve the first task using only calls with the same \(n\) and
\(\varepsilon\). We observe only whether bidder \(1\) wins
the entire supply on each call.

If \(\varepsilon<1/n\) and the original supply is \(C\ge1\),
all calls use \(C+n\) units and at most two additional steps
per bidder.
\end{theorem}

In the opening example, treat the four units left after giving
one to each bidder as the original supply. At loss below \(1/3\)
we can find the best division of those four units by asking
about bids for seven. At loss \(1/3\) we combine Alice's and
Bob's lists and ask about bids for six units, with only two
active bidders. Section~\ref{sec:merge} shows how to
recover the original division. In the other direction, exact
optimization gives
the Vickrey--Clarke--Groves (VCG) auction with one extra call per
bidder~\cite[Theorem~1.17 and Definition~1.19]{nisan07}. We prove
the theorem in Section~\ref{sec:reduction} using the cutoff formula
of Section~\ref{sec:structure}.

\Needspace{13\baselineskip}
\subsection{The cutoff for the full supply}\label{sec:measure}

For the cutoff analysis in Sections~\ref{sec:measure}--\ref{sec:structure},
\ref{sec:compare} and~\ref{sec:bonuses}, fix the public quantities
and a deterministic truthful auction with \(\alpha>1-1/n\).
At \(v\in\U\), vary only \(z_i\). A bid above \(W(v)/\alpha\)
wins all units since the welfare of every other allocation stays
fixed. Bidder \(i\)'s cutoff is
\begingroup\boldmath
\begin{equation}\label{eq:price}
 X_i(v)=\pi_i(m)+
   \max_{q<m}\{v_i(q)-\pi_i(q)\},
\end{equation}
\endgroup
where the maximum runs over attainable quantities. The prices
are fixed as \(z_i\) varies. Hence bidder \(i\) receives all
units above \(X_i\) and fewer below it.

Giving bidder \(i\) all the units would leave another bidder
empty-handed. By~\eqref{eq:essential}, this still violates
the guarantee after a small increase in \(z_i\).
The upper bound just established and the density of rational
bids therefore give
\begin{equation}\label{eq:bracket}
 z_i<X_i(v)\le W(v)/\alpha .
\end{equation}
At each profile in \(\U\), a positive quantity below \(m\)
attains the maximum in~\eqref{eq:price}. When two such profiles
differ only in \(i\)'s report, we can restrict both maxima to
positive quantities. Thus raising \(t_i\) alone, keeping \(h_i\)
fixed, raises \(X_i\) by exactly the same amount. A pointwise
increase in \(h_i\) raises \(X_i\) by at most the largest
increase at any quantity and never lowers it.

\Needspace{13\baselineskip}
\subsection{The cutoff as a weighted optimum}\label{sec:structure}

Consider a profile in \(\U\). Once the guarantee exceeds
\(1-1/n\), each bidder's cutoff is the best weighted welfare
among allocations that give everyone a unit.

\begin{theorem}[\textbf{Cutoffs for arbitrary lists}]\label{thm:cutoff}
Fix \(m>n\ge2\), the sets \(R_j\), and a deterministic truthful
auction with welfare guarantee \(\alpha>1-1/n\).
For each bidder \(i\) there are unique weights \(b_{ij}\), one
per bidder \(j\), independent
of the reports, with \(b_{ii}=1\) and
\(\alpha/n\le b_{ij}\le n/\alpha\), such that
\begingroup\boldmath
\begin{equation}\label{eq:structure}
 X_i(v)=\max_{\mathbf q\in\mathcal A_+}\sum_j b_{ij}v_j(q_j)
 \qquad(v\in\U).
\end{equation}
\endgroup
\end{theorem}

The theorem determines cutoff bids. The auction need not
select a maximizing allocation. Write \(b_j=b_{1j}\) for the
weights in bidder \(1\)'s row. These are Alice's weights in
Table~\ref{tab:cutoff}, with \(b_1=1\). If every \(R_j\)
contains \(m-n+1\), all rows are proportional, with
\(b_{ij}=b_j/b_i\) (Appendix~\ref{app:common}).

Why restrict the reports to \(\U\)? Consider an auction that
maximizes welfare with the truthful payments described in
Section~\ref{sec:reduction}. With four units, Alice and Carol
each value any positive quantity at one. Bob values one or two
units at one and three or four at ten. Giving Bob three units and Carol one yields eleven, the best
welfare without giving Alice all four. Thus Alice's cutoff is
eleven, while the best division serving everyone gives only three.
The auction's weights on \(\U\) are all one, as we can see by
varying nearly equal base values with no bonuses.

We prove Theorem~\ref{thm:cutoff} in Sections~\ref{sec:compare}
and~\ref{sec:bonuses}, with the zero base value case in
Appendix~\ref{app:zero}. Section~\ref{sec:compare} compares
two cutoffs at a time.
The difficulty with more bidders is that a rate of exchange
between two base values might depend on the others' reports.
The two rates obtained by
exchanging the bidders are polynomials in the other base values.
Their product is one, so both are constant. Comparing changes in a bidder's bonuses with
changes in her base value then fixes the weights across lists.
Section~\ref{sec:bonuses} determines which bonuses enter the
maximum.

\subsection{The time required at intermediate accuracies}\label{sec:exponent}

We now ask how the allowed loss determines the running time
of a deterministic truthful auction.

At \(\alpha=1-1/n\), the strict inequalities in~\eqref{eq:essential}
cannot hold.
Indeed, removing the lowest-value recipient from an optimum
costs at most \(W(v)/n\) at profile \(v\). We can still solve an exact problem with fewer bidders.
If all but \(k\) bidders report zero, we leave the units given
to those zero bidders unsold. This preserves the achieved and
optimal welfare, as well as the allocation and payment comparisons
for every active bidder. The last part of Theorem~\ref{thm:main}
then applies to the \(k\) active bidders whenever \(k\ge2\)
and \(k\varepsilon<1\). For \(0<\varepsilon<1\), the largest
number of active bidders \(k\le n\) with \(k\varepsilon<1\) is
\begin{equation}\label{eq:active}
 k=\min\{n,\lceil 1/\varepsilon\rceil-1\}.
\end{equation}
At \(\varepsilon=1/n\), for instance, \(k=n-1\). Each
active bidder can represent a group of original bidders.

We use the Exponential Time Hypothesis
(ETH)~\cite{ip01}, which says that for some \(\beta>0\),
no deterministic algorithm solves 3-SAT on \(n_{\mathrm{var}}\)
variables in time \(2^{\beta n_{\mathrm{var}}}\) times a polynomial
in the input length.

\begin{corollary}[\textbf{Running time at a given accuracy}]\label{thm:exponent}
Assume ETH. There are constants \(c>0\) and \(k_0\) such that
for every fixed \(n\) and rational \(0<\varepsilon<1\) with
\(k\ge k_0\) in~\eqref{eq:active}, no deterministic truthful
auction on unrestricted lists guarantees \(1-\varepsilon\) of
optimal welfare with an allocation rule running in time
{\boldmath\(O(N^{ck})\)}. The rule and the implicit constant
may depend on \(n\) and \(\varepsilon\).
\end{corollary}

Section~\ref{sec:accuracy} proves Corollary~\ref{thm:exponent}
by dividing the items among \(k\) bidders. The dependence on
\(k\) matches the known upper bound.
For \(k<n\), use the scheme of Dobzinski and
Nisan~\cite[Lemmas~3.2--3.4 and Theorem~3.5]{dn10} with
\(k\) distinguished bidders. It loses at most
\(1/(k+1)\le\varepsilon\). It enumerates the bidders and
one step or zero for each, then uses dynamic programming
for the rest. This takes \(N^{O(k)}\) time, including payments.
For \(k=n\), enumerating one step or zero for everyone gives
an exact optimum in the same bound.

The running time of the auction and the overhead of using it
to recover an exact optimum move in opposite directions. As
the allowed loss grows, the auction can run faster but
our reduction has to merge more lists. Section~\ref{sec:merge}
gives an overhead of \(M^{O(1+n\varepsilon)}\) for every
loss bound. Corollary~\ref{cor:overhead} shows that under ETH this
exponent is optimal up to a constant factor for calls with the same
\(n,\varepsilon\). Since
\(\min\{n,1/\varepsilon\}\cdot\max\{1,n\varepsilon\}=n\), the exponents
of the running time and of the overhead multiply to order \(n\),
the exponent of exact optimization.

\section{Comparing Two Bidders' Cutoffs}\label{sec:compare}

We first ask how much bidder \(j\)'s base value contributes to
bidder \(i\)'s cutoff. Truthfulness fixes the effect on \(j\)'s
own cutoff. To relate the two effects, we let the two bidders
compete for the full supply.

\subsection{The two cutoffs cannot move in opposite directions}

Fix distinct bidders \(i,j\). Starting at a profile in
\(\U\), raise only \(z_i,z_j\), possibly leaving one unchanged.
Either one of these bidders wins all \(m\) units or everyone
gets positive value. Indeed, in the absence of such a win,
the allocation has the same welfare at the old bids and the
new ones. It meets the old guarantee, so~\eqref{eq:essential}
applies.

Lin, Shi, and Xie~\cite[Lemma~2]{lsx26} compare two bidders
by moving both to bids that value only the full supply.
With other bidders present we need to preserve the preceding
alternatives. We choose common lower reports in \(\U\).
After forcing a different winner at each starting point, we
move both pairs of reports to the same final bids. Each winner
raises her bid for the full supply and the loser lowers hers.

\begin{lemma}[\textbf{No reversal of cutoffs}]\label{lem:order}
Let \(P,Q,D\in\U\) agree outside bidders \(i\ne j\).
For \(\ell\in\{i,j\}\), denote her reports at these profiles
by \(P_\ell,Q_\ell,D_\ell\), respectively. At every quantity
\(q\) with \(D_\ell(q)>0\), suppose
\(D_\ell(q)<\min\{P_\ell(q),Q_\ell(q)\}\). Then
\begingroup\boldmath
\begin{equation}\label{eq:order}
  \bigl(X_i(P)-X_i(Q)\bigr)\bigl(X_j(P)-X_j(Q)\bigr)\ge0 .
\end{equation}
\endgroup
\end{lemma}

\begin{proof}
We force opposite winners at the same reports. If the order
reverses, we can exchange \(P,Q\) and choose rational final
bids \(z_i^*,z_j^*\) for the full supply with
\[
 X_i(P)<z_i^*<X_i(Q),\qquad X_j(Q)<z_j^*<X_j(P).
\]
We first make \(i\) win from \(P\) with a bid below \(z_i^*\)
against a bid above \(z_j^*\).

\smallskip\noindent
\textbf{Changing the reports in either order.}
We add a common increment \(u_+>0\) to all of \(i\)'s values for nonzero quantities
at \(P\) and subtract a common decrement \(u_->0\) from all of \(j\)'s strictly
positive values. We leave her zeros unchanged. Take \(u_+,u_-\)
rational and small enough to preserve her positive values,
the strict gaps above \(D\), and membership in \(\U\) after
either or both changes. The strict inequalities and
\eqref{eq:bracket} allow us to choose rational intermediate
bids \(z_i',z_j'\) for the full supply satisfying
\[
 X_i(P)+u_+<z_i'<z_i^*,\qquad
 \max\{z_j^*,P_j(m)-u_-\}<z_j'<X_j(P)-u_- .
\]
Each bidder makes a single report combining her change with
the new bid for all units. Figure~\ref{fig:orders}(a) shows what each
order of changes rules out.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize,inner sep=0pt]
  \definecolor{otblue}{gray}{.10}
  \definecolor{otorange}{gray}{.42}
  \definecolor{otteal}{gray}{.68}
  \definecolor{otpurple}{gray}{.42}
  \definecolor{otgray}{gray}{.68}
  \def\halfHeight{1.00}
  \def\panelWidth{7.66}
  \def\panelGap{.72}
  \def\stepX{3.33}
  \def\testX{6.68}
  \def\stateX{2.42}
  \def\finishX{6.25}
  \def\cardWidth{2.41cm}
  \def\cardHeight{.97cm}
  \def\orderTitle{Two orders from \(P\)}
  \def\joinTitle{Two paths to the same reports}
  \def\firstText{\(i\) gets all \(m\)}
  \def\secondText{Each gets\\[1pt]at least one}
  \def\joinText{\(D\) with\\[1pt]\(z_i^*,z_j^*\)}
  \pgfmathsetmacro{\topY}{\halfHeight+.94}
  \pgfmathsetmacro{\midX}{\panelWidth+.5*\panelGap}
  \pgfmathsetmacro{\nextX}{\panelWidth+\panelGap}
  \tikzset{
    panel/.style={text=otblue,font=\small,anchor=base},
    source/.style={circle,fill=otblue,text=otblue!0,minimum size=.72cm,
                   font=\small},
    state/.style={text=otblue,draw=otpurple,fill=otgray!18,
                  line width=.5pt,rounded corners=1.6pt,
                  minimum width=\cardWidth,minimum height=\cardHeight},
    outcome/.style={state,fill=otblue!0,draw=otblue,line width=.75pt,
                    align=center,minimum height=1.28cm,minimum width=2.78cm},
    edge/.style={draw=otblue,line width=.64pt,-{Stealth[length=4.4pt,width=4pt]}},
    mover/.style={text=otblue,inner sep=1.8pt,fill=otblue!0},
    condition/.style={text=otblue,minimum width=1.75cm},
    rule/.style={line width=.5pt,draw=otteal}
  }
  \draw[rule] (\midX,-\halfHeight-.56) -- (\midX,\topY+.18);
  \node[panel] (orders) at (.5*\panelWidth,\topY)
        {\textbf{(a)}\enspace\orderTitle};
  \node[source] (startP) at (.36,0) {\(P\)};
  \node[state] (firstI) at (\stepX,\halfHeight) {\firstText};
  \node[state,align=center] (firstJ) at (\stepX,-\halfHeight) {\secondText};
  \node[condition] (excludeMiddle) at (\testX,\halfHeight)
        {\(q_j\in\{0,m\}\)};
  \node[condition] (excludeZero) at (\testX,-\halfHeight)
        {\(q_i>0\)};
  \draw[edge,rounded corners=4pt] (startP.north) |- (firstI.west)
        node[pos=.76,mover] {\(i\)};
  \draw[edge,rounded corners=4pt] (startP.south) |- (firstJ.west)
        node[pos=.76,mover] {\(j\)};
  \draw[edge] (firstI.east) -- node[mover] {\(j\)} (excludeMiddle.west);
  \draw[edge] (firstJ.east) -- node[mover] {\(i\)} (excludeZero.west);
  \begin{scope}[xshift=\nextX cm]
    \node[panel] (join) at (.5*\panelWidth,\topY)
          {\textbf{(b)}\enspace\joinTitle};
    \node[state] (fromP) at (\stateX,\halfHeight) {\(i\) gets all \(m\)};
    \node[state] (fromQ) at (\stateX,-\halfHeight) {\(j\) gets all \(m\)};
    \node[source] (tagP) at (.38,\halfHeight) {\(P\)};
    \node[source] (tagQ) at (.38,-\halfHeight) {\(Q\)};
    \draw[edge] (tagP.east) -- (fromP.west);
    \draw[edge] (tagQ.east) -- (fromQ.west);
    \node[outcome] (common) at (\finishX,0) {\joinText};
    \draw[edge,rounded corners=3pt] (fromP.east) -|
          node[pos=.23,mover,above] {\(i\) then \(j\)} (common.north);
    \draw[edge,rounded corners=3pt] (fromQ.east) -|
          node[pos=.23,mover,below] {\(j\) then \(i\)} (common.south);
  \end{scope}
\end{tikzpicture}
\caption{The two comparisons in Lemma~\ref{lem:order}.
In (a) each arrow names the bidder changing her report.
The gray boxes show the outcome after one change. Both
restrictions on the right hold after two changes and force
\(i\) to win. In (b) the gray boxes show the winners after
both changes, with the roles reversed at \(Q\). Each would
keep all \(m\) units at the same final reports.}\label{fig:orders}
\end{figure}

If \(i\) moves first, she wins all units since her cutoff
rises by \(u_+\). Bidder \(j\) now has zero units. Her change
strictly lowers every value below \(m\) that remains positive.
By~\eqref{eq:wm} she cannot obtain such a value. The alternatives
above leave her only zero or \(m\) units.

If \(j\) moves first, her cutoff falls by at most \(u_-\)
by~\eqref{eq:price}. She bids below it, so everyone gets
positive value. Bidder \(i\)'s change
raises the value of her old quantity by \(u_+\), which
excludes zero by~\eqref{eq:wm}. Both orders end at the same
reports. Bidder \(j\) cannot get a positive quantity below
\(m\), and \(i\) cannot get zero. By the alternatives above,
\(i\) wins all units.

\smallskip\noindent
\textbf{Reaching the same reports.}
In Figure~\ref{fig:orders}(b) we repeat the construction from
\(Q\) with the bidders exchanged. This
makes \(j\) win with a bid below \(z_j^*\) against a bid above
\(z_i^*\). In both constructions we now move to \(D\) with the
two bids for the full supply replaced by \(z_i^*,z_j^*\).
These bids are admissible by~\eqref{eq:bracket} and the
strict inequalities at \(D\).

We change the winner's report first. Only the value of \(m\)
rises, so the winner keeps all units by~\eqref{eq:wm}. The
loser then strictly lowers her bid for the full supply and
every value for a smaller quantity that is positive at the
destination. Starting from zero units,
she cannot get positive value by~\eqref{eq:wm}. The alternatives
at \(D\) force the winner to keep all units. This gives
two different winners at the same reports.
\end{proof}

\Needspace{14\baselineskip}
\subsection{How base values enter the cutoff}\label{sec:affine}

We show that each extra dollar of a bidder's base value adds
a fixed amount to the cutoff when the bonus schedules stay fixed.

At the profile \(v=(t,h)\), we write \(X_i(t,h)\) for \(X_i(v)\)
and \(W_{-j}(t,h)\) for \(W_{-j}(v)\). For fixed \(h\), let
\(\U_h=\{t>0:(t,h)\in\U\}\), where \(t>0\) means each base
value is positive. By an open
box of base values we mean the rational points of a product
of open real intervals. We first work on a box inside \(\U_h\),
so that any pair of points differing only in \(t_i,t_j\)
admits the common lower profile \(D\) in Lemma~\ref{lem:order}.

\begin{lemma}[\textbf{Affine dependence on base values}]\label{lem:affine}
For every bonus profile \(h\) and bidder \(i\) there are
slopes \(b_{ij}(h)\), one per bidder \(j\), and an intercept
\(f_i(h)\) such that throughout \(\U_h\),
\begingroup\boldmath
\begin{equation}\label{eq:affine}
 X_i(t,h)=\sum_{j=1}^n b_{ij}(h)t_j+f_i(h).
\end{equation}
\endgroup
Here \(b_{ii}(h)=1\), \(\alpha/n\le b_{ij}(h)\le n/\alpha\),
and \(f_i(0)=0\), where \(0\) denotes zero bonuses for all bidders.
\end{lemma}

\begin{proof}
We compare changes in two base values on a rectangle.
The two slopes we obtain are reciprocals, which also rules
out any dependence on the other base values.

\smallskip\noindent
\textbf{Finite differences in two coordinates.}
On a box in \(\U_h\), fix all base values except \(t_i,t_j\)
with \(i\ne j\). By~\eqref{eq:price} the parts of \(X_i,X_j\)
left after subtracting the bidders' own base values are
functions \(F,G\) of the other base value alone. Thus
\(X_i=t_i+F(t_j)\) and \(X_j=t_j+G(t_i)\). We use the interval argument
of Lin, Shi, and Xie~\cite[Lemma~3, first step]{lsx26}
on this rectangle. Here the two intervals may differ and
only rational reports are available.

Both functions are nondecreasing by~\eqref{eq:order} with
one coordinate fixed. We choose arbitrary subintervals with
rational endpoints on the \(t_i,t_j\) axes. Let their lengths
be \(\lambda_i,\lambda_j>0\), and let \(s_G,s_F\) be the respective
average slopes of \(G,F\) on them. Divide the first interval
into \(L_i\) equal pieces and the second into \(L_j\) equal
pieces. Write \(s_{G,\nu}\) and \(s_{F,\nu'}\) for the slopes on
pieces \(\nu=1,\ldots,L_i\) and \(\nu'=1,\ldots,L_j\), respectively.
The ratio of step lengths
is \(\omega=(\lambda_i/L_i)/(\lambda_j/L_j)\).

Raise \(t_i\) along piece \(\nu\) and lower \(t_j\) along piece \(\nu'\).
Dividing the changes in \(X_i,X_j\) by \(\lambda_j/L_j\) gives
\(\omega-s_{F,\nu'}\) and \(s_{G,\nu} \omega-1\). Each factor depends on just
one piece. Averaging~\eqref{eq:order} over all pairs gives
\begin{equation}\label{eq:average}
 0\le\frac{1}{L_i L_j}\sum_{\nu=1}^{L_i}\sum_{\nu'=1}^{L_j}
       (\omega-s_{F,\nu'})(s_{G,\nu} \omega-1)=(\omega-s_F)(s_G \omega-1).
\end{equation}
With the original intervals fixed, \(\omega\) ranges over the positive
rationals. Large and small \(\omega\) exclude \(s_G=0\) and \(s_F=0\),
respectively. If \(s_F\ne1/s_G\), a rational \(\omega\) between them
makes the product negative. Thus \(s_Fs_G=1\).
Fixing either interval now determines the average slope on
every subinterval of the other axis.

\smallskip\noindent
\textbf{Multilinear interpolation.}
Let \(K(h)=\max_{\mathbf q\in\mathcal A_+}\sum_j h_j(q_j)\)
be the largest total bonus when everyone receives a unit.
The best welfare on this set is \(\sum_j t_j+K(h)\). All other allocations are covered by the
problems with one bidder removed. Thus
\[
 \U_h=\Bigl\{t>0:\ \alpha\Bigl(\sum_j t_j+K(h)\Bigr)
                      >\max_j W_{-j}(t,h)\Bigr\}.
\]
These strict linear inequalities describe the rational points
of an open convex set. On any box, successive interpolation at
two rational points on each axis gives one polynomial of degree
at most one in each variable. The slopes of \(X_i\) in \(t_j\) and of \(X_j\) in \(t_i\)
are therefore polynomials in the remaining coordinates.
Their product is one on the rational points of the box, hence
identically one. Both polynomials must be constant.
The own slope is one, so all cutoffs are affine on the box.
The affine functions agree on overlapping boxes. Convexity lets
us connect any two points by a segment covered by a finite chain
of such boxes, giving~\eqref{eq:affine} throughout \(\U_h\).

\smallskip\noindent
\textbf{Bounds on the coefficients.}
Write \(\rho=\alpha n-(n-1)=1-n\varepsilon>0\) for the slack
in the bound \(n\varepsilon<1\). Choose a relative box width
\(0<\eta<\rho/(n-1)\). For all large rational \(T\), the box of base values
\(T<t_j<(1+\eta)T\) lies in \(\U_h\), since omitting a bidder
yields at most
\((n-1)(1+\eta)T+\sum_j h_j(m)<\alpha nT\).
In particular, the region is nonempty for every \(h\).
Taking all base values equal to \(T\) in
\eqref{eq:bracket} and letting \(T\) grow gives
\(\sum_j b_{ij}(h)\le n/\alpha\). Positivity and reciprocity
give the two bounds. When \(h=0\), equal base values work for
every \(T>0\). Letting \(T\) decrease to zero gives \(f_i(0)=0\).
\end{proof}

\Needspace{14\baselineskip}
\subsection{Why the weights are independent of bonuses}\label{sec:transfer}

We can measure the effect of a change in bidder \(j\)'s report
by a change in her base value alone. When we remove a bonus
we will use the case in which her cutoff stays fixed.

\begin{lemma}[\textbf{How one report changes all cutoffs}]\label{lem:transfer}
Suppose \(P=(t,h)\) and \(Q\) in \(\U\) have positive base
values and differ only in bidder
\(j\)'s report, with every value at \(Q\) weakly higher than
at \(P\). Let \(\Delta=X_j(Q)-X_j(P)\) be the change in \(j\)'s cutoff.
Write \(e_j\) for the \(j\)th unit vector and
\(P^j(s)=(t+s e_j,h)\) for a shift of \(s\) in \(j\)'s base
value alone. If \(P^j(s)\) lies in \(\U\) with positive base
values for all rational \(s\) near \(\Delta\), then for every
bidder \(i\),
\begingroup\boldmath
\begin{equation}\label{eq:transfer}
 X_i(Q)-X_i(P)=b_{ij}(h)\Delta .
\end{equation}
\endgroup
In particular, if \(\Delta=0\), every cutoff stays fixed.
\end{lemma}

\begin{proof}
The identity holds for \(i=j\) since \(b_{jj}(h)=1\).
Fix \(i\ne j\). By~\eqref{eq:price}, \(\Delta\ge0\) and
\(X_j(P^j(s))=X_j(P)+s\). To compare \(P^j(s)\) with \(Q\), we lower
\(t_i,t_j\) slightly at \(P\) to obtain \(D\) in
Lemma~\ref{lem:order}. If \(\Delta=0\) and \(s<0\), we lower
\(t_j\) by slightly more than \(|s|\). Openness permits these
changes for all \(s\) close enough to \(\Delta\).

For \(s<\Delta\), Lemma~\ref{lem:order} gives \(X_i(P^j(s))\le X_i(Q)\),
and for \(s>\Delta\) the inequality reverses. By
Lemma~\ref{lem:affine}, \(X_i(P^j(s))=X_i(P)+b_{ij}(h)s\).
Taking \textbf{one-sided limits} as rational \(s\) approaches
\(\Delta\) from below and above gives
\eqref{eq:transfer}. At zero the neighborhood condition follows
from \(P\in\U\).
\end{proof}

Now keep the base values fixed and increase \(h_j\) pointwise to
\(g_j\), leaving the other bonus schedules unchanged. Write \(g\)
for the resulting profile of bonuses and
\(\Delta_{\max}=\max_{1\le q\le m}(g_j(q)-h_j(q))\).
By~\eqref{eq:price} the increase in \(X_j\) lies in \([0,\Delta_{\max}]\).
On the large boxes of Lemma~\ref{lem:affine}, the slack
in~\eqref{eq:essential} grows linearly with \(T\), so both
bonus schedules and all the shifts needed by Lemma~\ref{lem:transfer}
are admissible. Hence
\begin{equation}\label{eq:bounded}
 0\le X_i(t,g)-X_i(t,h)\le b_{ij}(h)\Delta_{\max} .
\end{equation}
The difference of two affine functions of \(t\) stays bounded
on these expanding boxes only if their linear parts coincide.
Starting with zero bonuses and raising one bidder's bonus schedule at
a time gives \(b_{ij}(h)=b_{ij}(0)\) for every \(h\). This is
the weight \(b_{ij}\) of Theorem~\ref{thm:cutoff}. With the base terms canceled,
\eqref{eq:transfer} for this change becomes
\begin{equation}\label{eq:intercepts}
 f_i(g)-f_i(h)=b_{ij}\bigl(f_j(g)-f_j(h)\bigr).
\end{equation}

\section{Which Bonuses Enter the Cutoff?}\label{sec:bonuses}

We now show that the bonuses contribute exactly the largest
weighted sum that bidders can earn together. We start with
one bonus per bidder and then reduce arbitrary lists to that
case by combining or truncating bonuses.

Fix bidder \(i\). The intercept \(f_i(h)\) in~\eqref{eq:affine}
is the contribution of bonuses to \(X_i\). Applying~\eqref{eq:bounded}
one bidder at a time with large equal base values gives,
for any two bonus profiles \(h\le g\) ordered pointwise,
\begingroup\boldmath
\begin{equation}\label{eq:bonus-bound}
 0\le f_i(g)-f_i(h)\le\sum_j b_{ij}\max_{1\le q\le m}
                      \bigl(g_j(q)-h_j(q)\bigr).
\end{equation}
\endgroup

\subsection{One bonus per bidder}

Suppose Alice and Bob each gain six dollars at three units
and Carol has no bonus. With a \(99\%\) guarantee we can
choose base values that force the auction to award both bonuses.
Changing the base values leaves \(f_i\) unchanged.

\begin{lemma}[\textbf{Bonuses that fit together}]\label{lem:fit}
Let \(S\subseteq[n]\) be the bidders with a bonus. Suppose
each \(j\in S\) earns a single bonus \(x_j>0\) upon reaching
an allowed quantity \(q_j^*\ge2\).
If \(\sum_{j\in S}(q_j^*-1)\le C\), then
{\boldmath\(f_i(h)=\sum_{j\in S}b_{ij} x_j\)}.
\end{lemma}

\begin{proof}
If \(S\) is empty, the claim follows from \(f_i(0)=0\). Otherwise
write \(h^*\) for the bonus schedules with unit bonuses at
these quantities. We first use equal rational bonuses \(\bar x>0\)
and move part of each into the base value. Since
\(\alpha>1-1/n\), we can choose a reduction factor \(\theta\) for the bonus and
a multiplier \(\gamma\) for the highest value, both rational,
with
\[
 0<\theta<1<\gamma,\qquad n(1-\alpha)\gamma<\theta .
\]
Give everyone highest value \(\gamma\bar x\). For each \(j\in S\)
in turn we reduce her bonus to \(\theta\bar x\) and raise her
base value to keep her highest value fixed.

At every stage all highest values can be attained together.
Omitting a bidder or missing any bonus loses at least
\(\theta\bar x>(1-\alpha)n\gamma\bar x\). Hence all these profiles
lie in \(\U\), and the auction must award every bonus. When \(j\)
changes her report, the maximum in~\eqref{eq:price} at both
ends can be taken over quantities from \(q_j^*\) to \(m-1\).
Their values and prices stay fixed, so \(X_j\) stays fixed.
Only the lower values rise. Lemma~\ref{lem:transfer} with
\(\Delta=0\) keeps \(X_i\) fixed as well.

By~\eqref{eq:affine}, the rise in base values accounts for
the entire drop in the contribution of the bonuses,
\[
 f_i(\bar x h^*)-f_i(\theta\bar x h^*)=(1-\theta)\bar x\sum_{j\in S}b_{ij} .
\]
We repeat at scales \(\theta\bar x,\theta^2\bar x,\ldots\),
choosing the base values anew each time. By~\eqref{eq:bonus-bound}
and \(f_i(0)=0\), the residual is at most the current scale
times \(\sum_{j\in S}b_{ij}\), which tends to zero.
Summing the \textbf{geometric series} gives
\(f_i(\bar x h^*)=\bar x\sum_{j\in S}b_{ij}\).

For unequal bonuses choose \(\bar x\ge\max_{j\in S}x_j\).
The upper bounds in~\eqref{eq:bonus-bound} from zero to \(h\)
and from \(h\) to \(\bar x h^*\) sum to \(f_i(\bar x h^*)\).
Both must be tight.
\end{proof}

\subsection{Several bonuses per bidder}\label{sec:several}

\begin{proof}[Proof of Theorem~\ref{thm:cutoff}]
We obtain a lower bound from any proposed division. For the
upper bound we use a sequence of divisions chosen by the auction.

\smallskip\noindent
\textbf{Combining the bonuses earned.}
Fix a feasible allocation \(\mathbf q\in\mathcal A_+\). Replace \(h_j\) by a single bonus
of \(h_j(q_j)\) at the first quantity where it reaches that
value, or by zero if \(h_j(q_j)=0\). Each positive bonus is
at an allowed step no later than \(q_j\). They therefore fit
together. The replacement weakly lowers each bonus schedule pointwise,
so Lemma~\ref{lem:fit} and~\eqref{eq:bonus-bound} give
\[
 f_i(h)\ge\sum_j b_{ij} h_j(q_j).
\]

\smallskip\noindent
\textbf{Truncating a bidder's list.}
We choose equal base values so large that \((t,g)\in\U\)
for every profile of bonus schedules \(0\le g\le h\).
As in Lemma~\ref{lem:affine}, we need only make the sum of
the base values times \(\alpha\) exceed the best welfare
attainable without any one bidder at \(h\). Lowering bonuses
can only reduce that welfare or leave it unchanged.
Start at \(g=h\). At the current allocation \(\mathbf q\), if some
\(j\) receives less than her maximum bonus, replace her
bonus schedule by the truncated schedule \(g'_j\) defined by
\begingroup\boldmath
\[
 g'_j(q)=\min\{g_j(q),g_j(q_j)\}\qquad(1\le q\le m).
\]
\endgroup
This creates no new step. Her assigned quantity still attains
the maximum in~\eqref{eq:price}, since its value stays fixed
and no competing value rises. Hence \(X_j\) stays fixed.
Applying Lemma~\ref{lem:transfer} from the lower report to
the higher one keeps \(X_i\), and thus \(f_i\), fixed.

We use the new allocation after each change. Each change removes
at least one strict increase above the base. Eventually the
auction awards everyone her current maximum bonus. At this final
\(g,\mathbf q\), \eqref{eq:bonus-bound} gives
\[
 f_i(h)=f_i(g)\le\sum_j b_{ij}g_j(m)=\sum_j b_{ij}g_j(q_j)
                         \le\sum_j b_{ij}h_j(q_j).
\]
Together the two bounds give~\eqref{eq:structure} for positive
base values. Starting with equal positive base values and zero
bonuses, varying each base value in turn identifies the
coefficients uniquely.

Appendix~\ref{app:zero} treats zero base values by induction.
\end{proof}

\section{Recovering an Optimal Allocation}\label{sec:reduction}

An exact welfare value need not tell us who should receive
the units. We put the answer to both questions in one integer.
Its high digits give welfare and its low digits identify one
optimal allocation. Measuring a single bidder's cutoff to within
a fraction of a dollar will recover the integer.

\subsection{Recovering the optimum for the active bidders}\label{sec:encode}

\begin{proof}[Proof of Theorem~\ref{thm:main} for \(\varepsilon<1/n\)]
We work with \(k\ge2\) active bidders and \(k\varepsilon<1\).
Here \(k=n\). Later each active bidder can represent a group.
When applying Theorem~\ref{thm:cutoff} to the active bidders,
we use \(k\) in place of \(n\).

Let \(C\) be the original supply. We handle \(C=0\) directly.
For each bidder \(j\), let \(s_j\) count her steps plus the
option of taking zero units. Number these options in increasing
order of quantity. For \(r=0,\ldots,s_j-1\), let \(d_{jr}\)
and \(v_{jr}\) be the quantity and value of option \(r\).
Thus \(d_{j0}=v_{j0}=0\). Rounding down to the last step
attained preserves value. With \(r_j\) the option chosen for
bidder \(j\), write \(\mathbf r=(r_1,\ldots,r_k)\) for the
tuple of choices. The set of feasible tuples is
\[
 \mathcal R=\left\{\mathbf r:
  r_j\in\{0,\ldots,s_j-1\}\ \text{for each }j,\quad
  \sum_j d_{j r_j}\le C\right\}.
\]

\smallskip\noindent
\textit{Encoding an optimizer.}
Let \(D_{\mathrm{val}}\) be the product of the denominators of all
\(v_{jr}\). To distinguish tuples of equal welfare, we use
the option indices as digits. Write \(\Pi_j\) for the place
value of digit \(j\), with \(\Pi_1=1\), and \(\Pi\) for the
number of tuples before imposing the supply constraint.
Assign option \(r\) of bidder \(j\) an integer \emph{score}
\(a_{jr}\) by setting
\begin{equation}\label{eq:encode}
 \Pi_j=\prod_{\ell<j}s_\ell,\qquad \Pi=\prod_j s_j,\qquad
 a_{jr}=\Pi D_{\mathrm{val}} v_{jr}+\Pi_j r .
\end{equation}
The tuple's score is the sum of its option scores. Its low
digits \(\sum_j\Pi_j r_j\) uniquely identify the tuple and
lie between zero and \(\Pi-1\). Hence the maximum score
\(V=\max_{\mathbf r\in\mathcal R}\sum_j a_{j r_j}\) gives optimal
welfare \(\lfloor V/\Pi\rfloor/D_{\mathrm{val}}\). We recover an
optimal tuple by reading the remainder \(V\bmod \Pi\) in
radices \(s_1,\ldots,s_k\).
If only the value is needed for integer bids, we can simply
use \(a_{jr}=v_{jr}\).

\smallskip\noindent
\textit{Making all bidders indispensable.}
We run the auction on \(m=C+k\) units and move option \(r\)
to quantity \(1+d_{jr}\). Even the largest such quantity is
below \(m\). Let \(x_{jr}\) be bidder \(j\)'s cumulative
bonus at \(1+d_{jr}\), nondecreasing in \(r\) with
\(x_{j0}=0\). We bid \(t_j+x_{jr}\) at that quantity and
start \(z_j\) at the largest such bid. Write \(x=(x_{jr})\)
for the array of bonuses and \(X_1(t,x)\) for the cutoff at
these bids. The array specifies the schedules \(h_j\) by
holding each bonus fixed until the next listed quantity.
After one unit per active bidder the feasible tuples are
exactly \(\mathcal R\). At starting profiles in \(\U\),
Theorem~\ref{thm:cutoff} gives
\begin{equation}\label{eq:score}
 X_1(t,x)=\sum_j b_jt_j+
             \max_{\mathbf r\in\mathcal R}\sum_j b_j x_{j r_j}.
\end{equation}
We use the same auction and public quantities for every call,
so the same weights apply throughout.

\smallskip\noindent
\textit{Choosing the scale and precision.}
Let \(A=\sum_j\max_r a_{jr}\) be the sum of the largest
scores in the lists. If \(A=0\), the zero tuple is optimal.
Otherwise use the margin \(\rho=1-k\varepsilon>0\) to choose
a base value \(T\), an upper endpoint \(B\) for the search
and an error tolerance \(\delta\). Set
\begin{equation}\label{eq:precision}
 T=\left\lceil\frac{8k(A+1)}{\rho}\right\rceil,\qquad
 B=2(kT+4kA+1),\qquad \delta=\frac1{128kA}.
\end{equation}
The base \(T\) leaves room to rescale each score by as much
as \(4k\). At the starting bids write \(W,W_{-j}\) for the
welfare optima with and without \(j\). Whenever \(t_j\ge T\) and
\(\sum_j(t_j-T+\max_r x_{jr})\le4kA+1\), we have
\[
 \max_j W_{-j}\le(k-1)T+4kA+1<\alpha kT\le\alpha W,\qquad
 W/\alpha\le(kT+4kA+1)/\alpha<B.
\]
Thus the starting profile belongs to \(\U\). By~\eqref{eq:bracket}
we may bisect between bidder \(1\)'s current full-supply bid and
\(B\). We vary only that bid and ask whether she wins everything.
Either answer at a tie keeps the cutoff in the closed interval.
When the length is at most \(\delta\), we return the left
endpoint \(\widehat X_1(t,x)\) as our estimate of \(X_1(t,x)\).

\smallskip\noindent
\textit{Learning the weights.}
Write \(\one\) for the all-ones vector of length \(k\),
\(e_j\) for the \(j\)th unit vector and \(0\) for zero bonuses.
Write \(\widehat X^0\) for the first estimate, taken with
equal bases and no bonuses. To estimate \(b_j\) for \(j\ne1\),
raise only \(t_j\) by one. The estimates \(\widehat b_j\) are
given by
\[
 \widehat X^0=\widehat X_1(T\one,0),\qquad
 \widehat b_1=1,\qquad
 \widehat b_j=\widehat X_1(T\one+e_j,0)-\widehat X^0\quad(j\ne1).
\]
By~\eqref{eq:score}, \(|\widehat b_j-b_j|\le2\delta\).
Since \(b_j\ge\alpha/k>1/(2k)\), every estimate is at least
\(1/(4k)\).

\smallskip\noindent
\textit{Reading the answer.}
We set \(x_{jr}=a_{jr}/\widehat b_j\). Each row is
nondecreasing, and the row maxima sum to at most \(4kA\).
The relative error \(|b_j/\widehat b_j-1|\) is at most
\(1/(16A)\). Only one score per bidder enters any tuple,
so its weighted bonus differs from its score by at most
\(1/16\), regardless of list length. The same bound holds
for the maxima. One last measurement gives
\[
 \left|\widehat X_1(T\one,x)-\widehat X^0-V\right|
 \le 2\delta+1/16<1/2.
\]
We round to the nearest integer and decode by~\eqref{eq:encode}.

\smallskip\noindent
\textit{Cost of the calls.}
Each of the \(k+1\) measurements takes at most
\(L_{\mathrm{bis}}=\lceil\log_2(B/\delta)\rceil\) bisection calls. The first \(k\)
searches start at integers, so all estimated weights have
denominators dividing \(2^{L_{\mathrm{bis}}}\). The last search adds at most
\(L_{\mathrm{bis}}\) bits to the denominator of its initial left endpoint.
The bit lengths of \(D_{\mathrm{val}},\Pi,A\) are polynomial in the original
input length, so \(L_{\mathrm{bis}}\) and the bit length of every bid are
polynomial in that length and the bit length of \(\rho\).
The only possible new steps are at one and at \(m\).

\smallskip\noindent
\textit{From exact optimization to an auction.}
We use the exact allocation and compute each bidder's Clarke
pivot payment by solving once more with her report set to zero.
Her payment is the maximum welfare of the others less their
welfare in the chosen allocation. Her utility therefore equals
total welfare evaluated at her true values and the others'
reports, less a term independent of her report. Truthful
reporting maximizes this utility.
\end{proof}

\subsection{Merging lists to recover the full allocation}\label{sec:merge}

At loss \(1/3\) we can recover the optimum for three bidders
with two active reports. Consider the four extra units in
the opening example. Merge Alice's and Bob's lists. Together
they can earn \textdollar{}6 at two units and \textdollar{}11
at four, the latter by taking two units each. Carol can earn
\textdollar{}10 at four. We give the auction six units, one
for each active report plus four to divide. The third report
is empty. When we recover the optimum for the two lists,
the split recorded at \textdollar{}11 tells us how to serve
Alice and Bob.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
We give the overhead for all \(0\le\varepsilon<1\).
For \(\varepsilon<1/n\), Section~\ref{sec:encode} already gives
polynomial overhead. Otherwise take \(k\) from~\eqref{eq:active}
and divide the \(n\) bidders as evenly as possible into \(k\)
groups. Write \(n_{\max}=\lceil n/k\rceil\) for the largest group
size. Since \(2k\ge k+1\ge1/\varepsilon\), we have
\(n_{\max}\le1+2n\varepsilon\).

\smallskip\noindent
\textit{One list per group.}
For a group \(\mathcal G\subseteq[n]\), let \(u_{\mathcal G}(q)\) be its best
total value using at most \(q\) units, \(0\le q\le C\).
Using the original bidders' option indices, we set
\begin{equation}\label{eq:merge}
 u_{\mathcal G}(q)=\max\left\{\sum_{j\in\mathcal G} v_{j r_j}:
          \sum_{j\in\mathcal G}d_{j r_j}\le q,\quad
          r_j\in\{0,\ldots,s_j-1\}\right\}.
\end{equation}
Each \(s_j\) counts the zero option as in
Section~\ref{sec:encode}. We enumerate the \(\prod_{j\in\mathcal G}s_j\)
tuples and discard those using more than \(C\) units. We sort
the rest by total quantity, keeping a best tuple at each total.
Scanning in this order, we retain the zero option and each
strict improvement in value. At each retained step we store
the tuple attaining it. Thus we never need to scan all \(C\)
quantities.

Round each original quantity down to its last attained step
or zero. The resulting group totals give at least the original
welfare by~\eqref{eq:merge}. Conversely, round each
group's quantity down to the last retained step it reaches,
using the zero option if necessary. The stored tuple achieves
the group's value and uses no more units. Hence the optima
agree, and we can decode any optimal group allocation.

\smallskip\noindent
\textit{Cost of recovery.}
For \(k\ge2\), we fix the last \(n-k\) reports at zero as
in Section~\ref{sec:exponent}. Since \(k\varepsilon<1\),
Section~\ref{sec:encode} recovers an optimum for the \(k\)
lists using \(n\)-bidder calls with \(C+k\) units. If \(k=1\),
the last retained tuple already solves the problem.

Each tuple uses one input value per member. Clearing denominators
with their product gives sums of bit length \(O(N)\). Each group
has at most \((N+1)^{n_{\max}}\) tuples. Constructing the lists and
storing the maximizing tuples therefore takes \(M^{O(n_{\max})}\) time.
The overhead in Section~\ref{sec:encode} is polynomial in the
resulting input length and the bit length of \(\varepsilon\).
Thus the total overhead is \(M^{O(1+n\varepsilon)}\), which
is polynomial in \(M\) for \(n\varepsilon\le a\).
\end{proof}

\subsection{Three steps suffice for the lower bound}\label{sec:three}

Merging can introduce many steps. For the three-step bound
we use Section~\ref{sec:encode} directly. An item of size \(d_j\)
and profit \(a_j\) gives bidder \(j\) a single step in the
exact problem. After the shift, the
only possible steps are the three public quantities
in~\eqref{eq:domain}. The last measurement in~\eqref{eq:score}
compares the weighted bonuses of feasible sets. Dividing each
profit by its estimated weight lets us recover the maximum
unweighted profit. See Appendix~\ref{app:algorithm} for the
algorithm and Appendix~\ref{app:example} for an example.

\begin{corollary}[\textbf{Three steps}]\label{cor:three}
Fix any \(\tau>0\). Unless \(\mathrm P=\mathrm{NP}\),
no deterministic truthful auction with a polynomial-time
allocation rule guarantees {\boldmath\(1-n^{-\tau}\)} of
optimal welfare for every \(n\ge2\), even on lists of at most
three steps, including the empty list.
\end{corollary}

\begin{proof}
We reduce from \textbf{Subset Sum}~\cite[Problem~18]{karp72}.
For a positive integer target \(C\) we discard numbers larger
than \(C\) and handle fewer than two remaining numbers directly.
We take each of the \(k\) remaining positive numbers as both
size and profit. The maximum profit is \(C\) exactly when
some subset sums to \(C\).

Choose an integer exponent \(d_{\mathrm{pad}}\ge\max\{1,1/\tau\}\)
and set \(n=(2k)^{d_{\mathrm{pad}}}\). With \(n-k\) empty reports, the induced auction
on \(k\) active bidders loses at most \(1/(2k)\).
We use Section~\ref{sec:encode} with \(\rho=1/2\)
and supply \(C+k\). Every call uses at most three steps per
bidder. The padding is polynomial since \(d_{\mathrm{pad}}\) is fixed.
A polynomial-time allocation rule would decide Subset Sum in
polynomial time.
\end{proof}

A deterministic truthful FPTAS on this domain would give the
forbidden guarantee at \(\varepsilon=1/n\). Even if all bidders
must have positive base values in~\eqref{eq:domain}, the
reduction without padding suffices at \(\varepsilon=1/(2n)\).

Conversely, if \(\mathrm P=\mathrm{NP}\), the welfare decision
problem on arbitrary explicit lists is solvable in polynomial
time. An option tuple certifies any attainable lower bound.
After clearing denominators, binary search and self-reduction
give a deterministic exact optimizer, so Theorem~\ref{thm:main}
gives a polynomial-time truthful auction.

\Needspace{20\baselineskip}
\section{The Cost of Intermediate Accuracies}\label{sec:accuracy}

The reduction in Section~\ref{sec:encode} gives a lower bound when we fix
the number of bidders and the allowed loss before choosing
the auction. Here the length of a list matters. We track
the size of each call separately from the number of calls.

\subsection{The time to run the auction}\label{sec:auction-time}

\paragraph{One list per group.}
We take the \(k\) active bidders of~\eqref{eq:active}, with
\(k\ge2\), and fix the other \(n-k\) reports at zero.
For a target \(C\), give each active bidder \(j\) a set
\(S_j\subseteq\{0,\ldots,C\}\) containing zero. At each
positive quantity in \(S_j\) her value rises to that quantity.
Let \(q_j\in S_j\) be the quantity chosen for bidder \(j\).
The exact problem on \(C\) units is
\begin{equation}\label{eq:grouped}
 \max\left\{\sum_{j=1}^k q_j:
       q_j\in S_j,\ \sum_j q_j\le C\right\}.
\end{equation}
We need only its value. Thus the scores of
Section~\ref{sec:encode} are the integers in the lists
themselves. Their row maxima sum to at most \(kC\), and
\(\rho=1-k\varepsilon>0\). The number of calls and the bit
length per step are polynomial in \(k,\log(2C)\) and the
bit length of \(\rho\), independently of the number of steps.
Each call uses \(k+C\) units. In the last measurement, each
\(q\in S_j\) gives a step at \(1+q\), with a possible final
step at \(k+C\).

For example, keep the seven units and allow a loss of \(1/3\).
Let Carol bid zero. Reserving one unit each for Alice and Bob
leaves a capacity of five. Give Alice the numbers \(2,3\) and
Bob the number \(4\). Their sets of subset sums are
\(\{0,2,3,5\}\) and \(\{0,4\}\). Alice's step at six units
represents taking both her numbers. It fills the capacity
and still leaves her bid for seven free to vary.

\Needspace{12\baselineskip}
\begin{proof}[Proof of Corollary~\ref{thm:exponent}]
We fix \(n,\varepsilon\), and hence \(k\), before increasing
the input length. The choice of auction and the bit length of
\(\rho\) can therefore affect the running time only by a constant
factor. Suppose the allocation rule takes \(O(N^{ck})\) time for
a constant \(c>0\) chosen below.

\smallskip\noindent
\textbf{Sparse formulas.}
By the \textbf{sparsification lemma} of Impagliazzo, Paturi,
and Zane~\cite[Corollary~1]{ipz01}, ETH gives a clause density
bound \(c_{\mathrm{cl}}>0\) and an exponent \(\beta_{\mathrm{s}}>0\)
such that 3-SAT on \(n_{\mathrm{var}}\) variables and at most
\(c_{\mathrm{cl}}n_{\mathrm{var}}\) clauses cannot be decided in time
\(2^{\beta_{\mathrm{s}} n_{\mathrm{var}}}\operatorname{poly}(n_{\mathrm{var}})\).
Indeed, take \(\beta_{\mathrm{s}}=\beta/4\) for the ETH constant
\(\beta\) of Section~\ref{sec:exponent} and sparsify into at
most \(2^{\beta_{\mathrm{s}} n_{\mathrm{var}}}\) such formulas. A sparse
algorithm with that exponent would give exponent
\(2\beta_{\mathrm{s}}<\beta\) for arbitrary 3-SAT.

Set \(\Gamma=2+2c_{\mathrm{cl}}\). The usual reduction to Subset Sum
uses at most \(\Gamma n_{\mathrm{var}}\) numbers. Each number and the
target \(C\) have \(O(n_{\mathrm{var}})\)
bits. To see the size bound, use one decimal digit per
variable and per clause, with targets one and four respectively.
For each variable, its two truth values give two numbers.
Each has a one in that variable's digit and counts the literal
occurrences it satisfies in each clause digit. Two further
numbers per clause add one and two in that digit alone.
All other digits are zero. No carry is possible. Reaching
the target selects one truth value per variable and allows
each clause digit to reach four exactly when the clause is
satisfied.

\smallskip\noindent
\textbf{Grouping the numbers.}
Divide the numbers into \(k\) groups as evenly as possible.
For group \(j\), let \(S_j\) consist of its distinct subset
sums at most \(C\), including the empty sum. Since the numbers
are positive, the original target is attainable exactly when
the maximum recovered above equals \(C\). Each list has at most
\(2^{\lceil \Gamma n_{\mathrm{var}}/k\rceil}\) steps before the bid for the full
supply is added.
Since \(\sum_j\max S_j\le kC\), the number of allocation calls and the
bit length of each step are polynomial in \(n_{\mathrm{var}}\).
Write \(N_{\mathrm{call}}\) for the bit length of a query. Then
\[
 N_{\mathrm{call}}\le 2^{\Gamma n_{\mathrm{var}}/k}\operatorname{poly}(n_{\mathrm{var}}).
\]

For some absolute constant \(\kappa\), enumerating and sorting
the lists and writing the queries cost at most the first term
below. Raising the query length to the power \(ck\) accounts
for the second. Together they give a sparse 3-SAT algorithm
running in time
\begingroup\boldmath
\[
 \bigl(2^{\kappa \Gamma n_{\mathrm{var}}/k}+2^{c\Gamma n_{\mathrm{var}}}\bigr)
       \operatorname{poly}(n_{\mathrm{var}}).
\]
\endgroup
The polynomial may depend on the fixed \(n,\varepsilon\).
Choose \(c=\beta_{\mathrm{s}}/(4\Gamma)\) and
\(k_0\ge\max\{2,4\kappa \Gamma/\beta_{\mathrm{s}}\}\). For \(k\ge k_0\)
both exponents are at most \(\beta_{\mathrm{s}}n_{\mathrm{var}}/4\).
This contradicts the sparse lower bound.
\end{proof}

\paragraph{Vanishing loss.}
Assume ETH. Suppose a deterministic truthful auction on
unrestricted lists computes its allocation in time
\(O(N^{d_{\mathrm{time}}})\) for a fixed exponent \(d_{\mathrm{time}}\)
and its worst-case loss tends to zero with \(n\).
Choose an integer \(k'\ge k_0\) with \(ck'>d_{\mathrm{time}}\),
then fix \(n\ge k'\) large enough that the loss is below
\(1/k'\). For a rational \(\varepsilon\) strictly between that
loss and \(1/k'\), the active count in~\eqref{eq:active}
is at least \(k'\), contrary
to Corollary~\ref{thm:exponent}. This argument requires no
specified rate of convergence.

\subsection{How much overhead is necessary?}\label{sec:overhead}

Theorem~\ref{thm:main} allows the degree of the polynomial
to depend on the constant \(a\). We show why this dependence
is necessary. We consider deterministic reductions that solve
the exact problem for \(n\) bidders using calls to an auction
with the same \(n\) and loss bound \(\varepsilon\). Such a
reduction must work for every deterministic truthful auction
meeting that guarantee. We even allow each call to return the
allocation and payments.

\begin{corollary}[\textbf{Overhead at a given accuracy}]\label{cor:overhead}
Assume ETH. There is an absolute constant \(c_*>0\) such that
the following holds for every sufficiently large fixed \(n\)
and every fixed rational \(0\le\varepsilon<1\). On unrestricted
lists, suppose a deterministic reduction turns every deterministic
truthful auction for \(n\) bidders with loss at most
\(\varepsilon\) into an exact welfare maximizer for \(n\) bidders.
If its overhead is \(O(N^\xi)\), then
\begingroup\boldmath
\begin{equation}\label{eq:overhead}
 \xi\ge c_*\max\{1,n\varepsilon\}.
\end{equation}
\endgroup
The reduction and the implicit constant may depend on \(n\)
and \(\varepsilon\).
\end{corollary}

\begin{proof}
We answer the calls with the fast auction of
Section~\ref{sec:exponent}. Take \(k\) from~\eqref{eq:active},
setting \(k=n\) at zero loss. On a query of length \(N_{\mathrm{call}}\),
this auction computes the allocation and payments in time
\(O(N_{\mathrm{call}}^{c_{\mathrm{auc}} k})\) for an absolute constant
\(c_{\mathrm{auc}}\ge1\).
Both the number of calls and their lengths are \(O(N^\xi)\).
Simulating the calls gives an exact optimizer running in time
\(O(N^{\xi(1+c_{\mathrm{auc}} k)})\).

Any exact optimizer gives a truthful allocation rule with VCG
payments. Apply Corollary~\ref{thm:exponent} at loss \(1/(2n)\),
where the active count is \(n\). The corollary bounds the time
for the allocation alone. Hence \(\xi(1+c_{\mathrm{auc}} k)>cn\). Since
\(k\le n\) and \(k\varepsilon<1\),
\[
 \xi>\frac{c}{1+c_{\mathrm{auc}}}\frac{n}{k}
      \ge\frac{c}{1+c_{\mathrm{auc}}}\max\{1,n\varepsilon\}.
\]
\end{proof}

For fixed \(n,\varepsilon\), the length \(M\) differs from
\(N\) by a constant. Together with Section~\ref{sec:merge},
Corollary~\ref{cor:overhead} gives an optimal overhead exponent of
\(\Theta(1+n\varepsilon)\). A uniform polynomial overhead
is therefore possible exactly when \(n\varepsilon\) stays
bounded. The upper bound merges lists and so needs steps at new
quantities. Appendix~\ref{sec:sharp} fixes three quantities per
bidder in advance and shows that loss \(1/n\) can then be the exact
boundary.

\section{Which Packing Problems Admit the Same Reduction?}\label{sec:packing}

To compare cutoffs we needed each bidder to be able to win
everything and leave the others with nothing. This section extends
the cutoff formula to any finite set of options with this feature,
and then builds such an auction from every binary packing problem.
What the cutoffs let us compute depends on which allocations remain
feasible once everyone receives service.

\subsection{Winning exclusive service}\label{sec:options}

All \(k\ge2\) bidders are active. Bidder \(j\)'s option \(q_j\)
can be no service \(0_j\), an ordinary option in a finite
nonempty partially ordered set \(E_j\), or an \emph{exclusive
option} \(\star_j\). In our example one through six units
are ordinary and seven is exclusive. The public set
\(\mathcal A\) of feasible tuples \(\mathbf q=(q_1,\ldots,q_k)\)
satisfies two conditions.
\begin{enumerate}
\item Some tuple serves everyone ordinarily, that is,
\(\mathcal A_+=\mathcal A\cap\prod_j E_j\ne\varnothing\).
\item For each \(j\), exactly one feasible tuple gives \(j\)
her exclusive option. It gives everyone else no service.
\end{enumerate}
Bidder \(j\)'s report \(v_j\) values \(0_j\) at zero and
assigns each ordinary option any nonnegative rational value
respecting the order. Her exclusive bid \(z_j\) can be any
rational amount at least as high as every ordinary value.
We also cover strictly positive ordinary values. Outcomes
always valued alike can represent one option.

At reports \(v=(v_j)\), maximize \(\sum_j v_j(q_j)\) over
\(\mathcal A\) to get \(W(v)\). For \(W_{-j}(v)\), omit
\(j\)'s value but keep \(\mathcal A\) fixed. As in~\eqref{eq:essential},
\(\U\) consists of the reports with
\(\alpha W(v)>\max_j W_{-j}(v)\). Varying only \(z_i\)
gives the cutoff \(X_i(v)\) for winning \(\star_i\).

\begin{theorem}[\textbf{Cutoffs for finite options}]\label{thm:options}
Fix a deterministic truthful mechanism with guarantee
\(1-1/k<\alpha\le1\). For each bidder \(i\), there is a unique
row of weights \(b_{ij}\), one per bidder \(j\), with \(b_{ii}=1\) and
\(\alpha/k\le b_{ij}\le k/\alpha\) such that her cutoff for
the exclusive option satisfies
\begin{equation}\label{eq:options}
 X_i(v)=\max_{\mathbf q\in\mathcal A_+}\sum_j b_{ij}v_j(q_j)
 \qquad(v\in\U).
\end{equation}
\end{theorem}

Vary only Alice's exclusive bid. Her cutoff reveals the
best total value at her weights among outcomes serving
everyone. This holds even if withdrawing service
can violate feasibility.

\begin{proof}
We adapt Theorem~\ref{thm:cutoff} by using exclusivity to
compare bids and ordering bonuses by value.

\smallskip\noindent
\textit{Comparing cutoffs.}
In~\eqref{eq:price} we replace \(m\) by \(\star_i\) and
maximize over attainable options other than \(\star_i\).
The bound~\eqref{eq:bracket} holds because increasing \(z_i\)
leaves the welfare of every other tuple unchanged. If we raise
two exclusive bids from a profile in \(\U\) and neither bidder
wins her exclusive option, the outcome meets the old guarantee.
Everyone then gets positive value. Otherwise one of the two
bidders wins and the other gets no service.
These are exactly the alternatives in Lemma~\ref{lem:order}.
Both orders of report changes in that lemma remain admissible.
Adding a constant to all nonzero options, or subtracting a small
constant from just the strictly positive values, preserves the
partial order. Weak monotonicity therefore gives~\eqref{eq:order}.

\smallskip\noindent
\textit{Fixed weights.}
We take \(t_j=\min_{q_j\in E_j}v_j(q_j)\) and write \(h_j\)
for the excess over \(t_j\) on ordinary and exclusive options.
For positive \(t_j\), the best welfare with everyone served is
\(\sum_j t_j+\max_{\mathbf q\in\mathcal A_+}\sum_j h_j(q_j)\).
For fixed \(h\), the inequalities defining \(\U_h\) are
again linear in the base values. In the large boxes of
Lemma~\ref{lem:affine} with \(k\) bidders, serving everyone
gives at least \(kT\), while ignoring a bidder gives at most
\((k-1)(1+\eta)T+\sum_j h_j(\star_j)\).
The rectangle and interpolation arguments now give
\eqref{eq:affine}. Lemma~\ref{lem:transfer} and the comparison
on large boxes use just the cutoff formula for a fixed menu
and~\eqref{eq:order}. Thus the weights are independent of
all reports and~\eqref{eq:bonus-bound} holds over options.

\smallskip\noindent
\textit{Which bonuses fit.}
In Lemma~\ref{lem:fit} a bidder can earn her bonus on any
proper subset of ordinary options closed under moving up in
the order, and on the exclusive option. We require a tuple
in \(\mathcal A_+\) that earns all the bonuses. This tuple attains every
highest value throughout the proof of that lemma. The same
loss comparison forces the mechanism to award all the bonuses,
so moving part of each into its base again leaves all cutoffs
fixed.

Fix \(\mathbf q\in\mathcal A_+\). For each bidder \(j\), replace
her schedule by a single bonus of \(h_j(q_j)\) on all options
where she originally earned at least that much, and zero
elsewhere. These schedules are weakly lower and \(\mathbf q\)
earns all their bonuses. This gives the lower bound in~\eqref{eq:options}.
For the upper bound, truncate each selected bidder's schedule
at the bonus earned by her current option, as in
Section~\ref{sec:several}. Each truncation preserves the order
and eliminates at least one distinct value. The argument
therefore ends with a tuple earning every remaining bonus.

Varying nearly equal base values with no bonuses identifies
the weights. At zero bases, the same shifts of nonzero options
and \(2kb_{ji}>1\) give the two inequalities in
Appendix~\ref{app:zero}. The squeeze there gives~\eqref{eq:options}.
\end{proof}

\paragraph{Recovering an optimal tuple.}
For explicit ordinary options we can recover an optimal tuple
in \(\mathcal A_+\) for any nonnegative rational values
respecting the orders. Number bidder \(j\)'s \(s_j=|E_j|\)
ordinary options from zero in an order extending her partial
order. Index zero now names an ordinary option. No service
\(0_j\) is outside this list. With \(v_{jr}\) the target value
of ordinary option \(r\), the scores \(a_{jr}\) in
\eqref{eq:encode} respect the order. If all lists are singletons
the tuple is known. Otherwise \(A=\sum_j\max_r a_{jr}>0\).
For a rational loss bound \(0\le\varepsilon<1/k\) use
\(\rho=1-k\varepsilon\) and \(T,B,\delta\) from~\eqref{eq:precision}.
Estimate each weight \(b_j\) on constant ordinary reports as
in Section~\ref{sec:encode}. Bid \(T+a_{jr}/\widehat b_j\)
on option \(r\), starting the exclusive bid at the highest
ordinary value. Here \(T\) is a common offset. The lowest
ordinary bid \(t_j\) can exceed \(T\). Use~\eqref{eq:options} in place of~\eqref{eq:score}.
The error and bit bounds are unchanged.

\paragraph{Why one exclusive bidder does not suffice.}
Suppose only Alice can buy the entire supply. Let \(t_1,t_2\)
be Alice's and Bob's ordinary values, respectively, and
\(z_1\ge t_1\) Alice's exclusive bid. We allow ordinary
service to both, exclusive service to Alice and withdrawal
of service from either bidder. Set \(\phi(t_2)=t_2+\min\{t_2,1\}/4\).
If \(z_1>t_1+\phi(t_2)\), serve Alice exclusively at price
\(\phi(t_2)\). Otherwise serve both, charging Bob
\(\phi^{-1}(z_1-t_1)\), the unique bid at which Alice is
indifferent. All other payments are zero. These
are the two bidders' respective threshold prices, so the rule
is truthful. It guarantees \(4/5\) since
\(t_2\le\phi(t_2)\le5t_2/4\). At \(z_1=t_1=t_2>0\) both
bidders are indispensable, yet Alice's cutoff \(t_1+\phi(t_2)\)
gives different weights to Bob's dollar below and above one.

\subsection{A three-option auction for every binary packing problem}\label{sec:binary}

In binary packing a vector \(\mathbf y=(y_1,\ldots,y_k)\)
records which of \(k\) items we select, with \(y_j=1\) for a
selected item and \(y_j=0\) otherwise. For nonnegative rational item values
\(\mathbf c=(c_1,\ldots,c_k)\), we maximize
\(\mathbf c\cdot\mathbf y=\sum_j c_jy_j\) over a nonempty
public family \(\mathcal F\subseteq\{0,1\}^k\). The family is downward
closed, meaning that changing any ones to zeros preserves
feasibility. We consider families whose dimension \(k\)
is polynomial in the length of the public description.
Dughmi and Roughgarden~\cite[Theorem~4.2]{dr14} show that
a welfare-maximization problem of this form with an FPTAS
has a truthful-in-expectation FPTAS. Both the running time
and the welfare guarantee are in expectation on every input.

Deterministic truthfulness depends on the bids allowed.
Knapsack with one private profit per item admits a deterministic
truthful FPTAS~\cite{bkv05}. With the three nonzero options
below, any such scheme lets us solve packing exactly.

\begin{theorem}[\textbf{Binary packing}]\label{thm:packing}
For every such binary packing family with \(k\ge2\) coordinates
there is a \(k\)-bidder auction with three nonzero options per
bidder and the following properties.
\begin{enumerate}
\item An FPTAS for packing gives a truthful-in-expectation
FPTAS for the auction.
\item At any rational loss bound \(0\le\varepsilon<1/k\),
deterministic truthful implementation and exact optimization
over \(\mathcal F\) reduce to each other with polynomial
overhead. At loss \(1/k\), a deterministic truthful auction
can use just \(2k\) fixed allocations.
\end{enumerate}
\end{theorem}

The packing constraints apply only when everyone receives
service. Dropping any bidder makes all other upgrades feasible.

\begin{proof}
\textit{The options.}
Bidder \(j\) values
basic service, upgraded service and exclusive service at
\(t_j\le u_j\le z_j\), respectively. Any one bidder can be
served exclusively. Without an exclusive winner, any proper
subset of bidders can receive any mix of basic and upgraded
service. When everyone receives service, the vector indicating
who upgrades must belong to \(\mathcal F\). Thus \(y_j=1\)
means that bidder \(j\) receives upgraded service.

\smallskip\noindent
\textit{Truthfulness in expectation.}
Use one binary variable for each of the \(3k\) nonzero options and
allow at most one per bidder. Withdrawing service preserves
feasibility, so these vectors form a binary packing family.
To apply the randomized reduction we allow arbitrary
nonnegative objective coefficients \(t_j,u_j,z_j\) on these
coordinates, including coefficients out of order. Write
\(\bar v_j=\max\{t_j,u_j\}\) for the better ordinary value.
The optimum is
\begin{equation}\label{eq:binary}
 \max\left\{\max_j z_j,\quad
 \sum_j \bar v_j-\min_j \bar v_j,\quad
 \sum_j t_j+\max_{\mathbf y\in\mathcal F}\sum_j \max\{u_j-t_j,0\}y_j\right\}.
\end{equation}
The terms cover an exclusive winner, partial service and
service to all. In the last term we can remove any unprofitable
upgrade by downward closure of \(\mathcal F\). Its constant
term is nonnegative. Thus approximating the inner maximum
suffices for the same approximation to the whole objective.
Dughmi and Roughgarden's theorem now applies. Restricting
each bidder to values on her own three coordinates and to
ordered reports preserves truthfulness in expectation.

\smallskip\noindent
\textit{Deterministic truthfulness.}
At loss \(1/k\) we compare \(2k\) fixed allocations. In \(k\) of
them one bidder gets exclusive service. In the other \(k\) one
bidder gets no service and everyone else is upgraded. For ordered
reports these attain the first two terms of~\eqref{eq:binary}.
From an optimum serving everyone, dropping the least valuable
bidder and upgrading the rest keeps at least \(1-1/k\) of the
welfare. We maximize over the fixed allocations with VCG payments.

Exact packing solves~\eqref{eq:binary} and hence implements VCG.
Conversely, the
ordinary tuples serving everyone correspond exactly to
\(\mathcal F\). We set the target values for basic service
and an upgrade to zero and \(c_j\), respectively. The reduction
after Theorem~\ref{thm:options} recovers a maximizer of \(\mathbf c\cdot\mathbf y\).
\end{proof}

In particular, when packing admits an FPTAS and exact packing
is NP-hard, the constructed auction separates the two
incentive requirements unless \(\mathrm P=\mathrm{NP}\).
A deterministic truthful FPTAS would suffice at
\(\varepsilon=1/(2k)\).

Appendix~\ref{app:projects} allows one bidder to value every
project. Appendix~\ref{sec:scheduling} applies
Theorem~\ref{thm:options} to scheduling when each bidder
values only her own job.

\section{Discussion and Open Questions}\label{sec:questions}
One step per bidder admits a deterministic truthful FPTAS.
Our reduction uses the third step to vary Alice's bid for
all seven units while fixing her other two values. Do two
steps already rule out such a scheme?

For lists of at most three steps, can a deterministic truthful
auction guarantee \(1-\varepsilon\) of optimal welfare in time
\(\psi(1/\varepsilon)M^{O(1)}\) for some function \(\psi\)
of the accuracy alone?
Under ETH, Corollary~\ref{thm:exponent} rules this
out on unrestricted lists. Its proof uses arbitrarily long
lists even for fixed \(\varepsilon\).

Is there a universally truthful FPTAS on unrestricted lists
with expected welfare at least \(1-\varepsilon\) times the optimum
and expected running time polynomial in \(M\) and \(1/\varepsilon\)?

\paragraph{What makes high accuracy expensive?}
The two divisions in our example differ by just one dollar.
Even if the auction may forgo that dollar, its answers on
other bids let us recover it. On unrestricted lists this
makes high accuracy costly when the auction must be both
deterministic and truthful. A designer can retain an FPTAS
by requiring truthfulness in expectation or by restricting
bids to one step or to single-crossing lists accessible by
rank. With deterministic truthfulness and unrestricted lists,
each fixed accuracy is attainable in polynomial time, but
under ETH the exponent must grow as the allowed loss
shrinks and the number of bidders grows.

\Needspace{10\baselineskip}
\section*{AI Use Statement}
\addcontentsline{toc}{section}{AI Use Statement}

We used generative AI tools, including Codex and Claude, to search the
literature, develop proofs, look for counterexamples, draft
and revise the paper, and write Python code.

The human authors recognized a common structure in two earlier
arguments and saw how to combine them here. In their work on two
bidders, Lin, Shi, and Xie~\cite[Lemmas~2 and~3]{lsx26}
compared the cutoffs
for winning the entire supply across different reports.
In studying auctions for heterogeneous goods, we had identified
reports at which leaving out any one bidder would violate the
welfare guarantee. Starting from such reports lets us compare
two bidders' cutoffs even when other bidders are present.
Sections~\ref{sec:compare} and~\ref{sec:bonuses} develop this
observation into a formula for the weighted optimum.

The authors also proposed merging lists to allow larger losses.
With AI assistance we worked out how to recover each bidder's
allocation and how group size affects running time.

A separate AI review examined earlier versions of the cutoff
argument and the time lower bound in Corollary~\ref{thm:exponent}.
For \(26{,}000\) small combinations of bids and groupings, we
checked welfare and recovered allocations against direct
enumeration using exact rational arithmetic. We used SymPy,
Z3 and cvc5 to check individual identities and inequalities.
The proofs do not rely on these computations.

\clearpage
\begingroup
\small
\AddToHook{env/thebibliography/begin}{\setlength{\parskip}{0pt}}
\bibliographystyle{alpha}
\bibliography{references}
\endgroup

\clearpage
\appendix
\section{Measuring the Cutoff from Allocations}\label{app:measurements}

\subsection{One bit per call}\label{app:algorithm}

For capacity \(C\) and \(k\ge2\) items with sizes \(1\le d_j\le C\)
and integer profits \(a_j\ge0\), suppose \(A=\sum_j a_j>0\).
Fix a rational loss bound \(0\le\varepsilon<1/k\). Use \(m=C+k\),
\(\rho=1-k\varepsilon\) and the base \(T\), upper endpoint \(B\)
and tolerance \(\delta\) from~\eqref{eq:precision}. Vary the
vectors of bases \(t\), bonuses \(x\) and full-supply bids \(z\)
in~\eqref{eq:domain}. With one upgrade each, \(x_j=x_{j1}\)
in the array of Section~\ref{sec:encode}. Here \(\one,0\)
are the constant vectors of ones and zeros, \(e_j\) is the
\(j\)th unit vector and \(\widehat X^0,\widehat b_j\) estimate
the initial cutoff and weights.

\begin{algorithm}[H]
\caption{Recovering the maximum profit}\label{alg:recover}
\small
\begin{algorithmic}[1]
\Function{Measure}{$t,x$}
  \State Set \(z_j\gets t_j+x_j\) for all \(j\).
  \State Set the lower endpoint \(B_-\gets z_1\) and upper endpoint \(B_+\gets B\).
  \While{\(B_+-B_->\delta\)}
    \State Set \(z_1\) to the midpoint of \([B_-,B_+]\). At a tie, either half keeps the cutoff.
    \State Ask whether bidder \(1\) gets all \(m\) units under~\eqref{eq:domain}, omitting zero increases.
    \State If yes, set \(B_+\gets z_1\). Otherwise set \(B_-\gets z_1\).
  \EndWhile
  \State \Return \(B_-\)
\EndFunction
\Statex
\State \(t\gets T\one\), \(\widehat b_1\gets1\), \(\widehat X^0\gets\Call{Measure}{t,0}\)
\For{\(j=2,\ldots,k\)}
  \State \(\widehat b_j\gets\Call{Measure}{t+e_j,0}-\widehat X^0\)
\EndFor
\State Set \(x_j\gets a_j/\widehat b_j\) for all \(j\).
\State \Return the nearest integer to \(\Call{Measure}{t,x}-\widehat X^0\).
\end{algorithmic}
\end{algorithm}

\subsection{When the wrong division wins}\label{app:example}

Keep the seven units and \(\$100\) base values. With bonuses
of \(\$101,\$100,\$200\) for Alice, Bob and Carol, welfare is
\(501\) at the optimum \((3,3,1)\) and \(500\) at \((1,1,5)\).

Multiply Carol's bids by \(101/100\), run VCG~\cite[Theorem~1.17]{nisan07}
and divide her payment by the same factor. Scaling her VCG
utility by \(100/101\) preserves truthfulness. Weighted welfare
lies between welfare and \(101/100\) times welfare, giving a
\(100/101\) guarantee.

In Table~\ref{tab:measured} Alice has unit weight. Her cutoff
is the best weighted welfare when she gets fewer than seven
units. At \(\alpha=99\%\), condition~\eqref{eq:essential} holds
since omitting a bidder yields at most \(201\) in the first
three rows and \(401\) in the last two.

\begin{table}[H]
\centering\small
\caption{Alice's cutoff in dollars. Each change starts from the first row.}
\label{tab:measured}
\medskip
\begin{tabular}{@{}lrr@{}}
\toprule
Starting bids & Cutoff & Increase\\
\midrule
All base values \(100\), no bonuses & \(301\) & \(0\)\\
Raise Bob's base value to \(101\) & \(302\) & \(1\)\\
Raise Carol's base value to \(101\) & \(302.01\) & \(1.01\)\\
Use bonuses \((101,100,200)\) & \(503\) & \(202\)\\
Use bonuses \((101,100,20000/101)\) & \(502\) & \(201\)\\
\bottomrule
\end{tabular}
\end{table}

The first two increases give weights \(1\) and \(1.01\).
With profits as bonuses Carol wins five units and the cutoff
rises by \(202\), one dollar too much. Dividing her bonus by
\(1.01\) restores its weighted value to \(200\). The rise of
\(201\) gives the maximum profit.

\section{Cutoffs with Zero Base Values}\label{app:zero}

We extend~\eqref{eq:structure} to all reports in \(\U\) by
induction on the number of zero base values.

\begin{proof}[Proof of Theorem~\ref{thm:cutoff} for zero base values]
The case of positive base values follows from
Section~\ref{sec:several}. Fix \(P=(t,h)\in\U\) with at least
one zero base value. Suppose the formula holds for all profiles
in \(\U\) with fewer zero base values.
As in Lemma~\ref{lem:transfer}, \(P^j(s)\) raises \(t_j\)
alone by \(s\).
For each \(j\) with \(t_j=0\), a small rational \(s>0\) leaves
\(P^j(s)\) in \(\U\) with fewer zeros. Both \(X_j\) and the
proposed formula rise by exactly \(s\). Subtracting \(s\)
gives~\eqref{eq:structure} for every bidder with zero base
value at every profile with this number of zeros.

For a remaining bidder \(i\), fix such a \(j\). Applying the
formula for \(j\) also at \(P^i(2ns)\), we get
\[
 X_j(P)<X_j(P^j(s))<X_j(P^i(2ns))
 \qquad\text{since }2n b_{ji}\ge 2\alpha>1 .
\]
For small \(s\) all three profiles lie in \(\U\). Slightly
lowering the strictly positive values of \(i,j\) at \(P\),
leaving their zeros fixed, gives a common \(D\) for
Lemma~\ref{lem:order}. Hence
\[
 X_i(P)\le X_i(P^j(s))\le X_i(P^i(2ns))=X_i(P)+2ns .
\]
The middle term has the claimed formula by induction.
We need no continuity assumption on the auction. As \(s\)
decreases to zero, the \textbf{squeeze~theorem} gives
the formula at \(P\).
\end{proof}

\section{When the Cutoffs Have Proportional Weights}\label{app:common}

One row of weights suffices for the reduction. Here we show
why the rows agree up to scale when every \(R_j\) contains
\(m-n+1\). In the seven-unit example, now allow all three bidders to
add a step at five units. No two bidders can earn that bonus
while everyone receives a unit.

\begin{proof}[Proof of the proportionality claim in Section~\ref{sec:structure}]
Give only bidder \(j\ne1\) a bonus of one at \(m-n+1\).
Now give bidder \(1\) a bonus \(x_1\) there as well. We choose
\(x_1\) rational and large enough that \(x_1 b_{i1}>b_{ij}\)
for every \(i\). The two bonuses cannot be earned together
in \(\mathcal A_+\). For large equal base values,
\eqref{eq:structure} gives the increase in \(X_i\) on the
left below, and~\eqref{eq:intercepts} gives the same increase
from bidder \(1\)'s cutoff on the right,
\[
 x_1 b_{i1}-b_{ij}=b_{i1}(x_1-b_{1j}).
\]
Thus \(b_{ij}=b_{i1}b_{1j}\), also for \(j=1\). Taking \(j=i\)
gives \(b_{i1}=1/b_{1i}\). Since \(b_j=b_{1j}\), we obtain
\(b_{ij}=b_j/b_i\).
\end{proof}

\section{A Sharp Threshold on Three Public Quantities}\label{sec:sharp}

At loss \(1/k\) with \(k\ge3\), merging a pair of unrestricted lists
lets us recover the optimum for all \(k\) bidders using \(k-1\)
active bidders. The merged list need not respect quantities fixed in
advance. We give a family with three public quantities per bidder
where comparing a few fixed allocations attains loss \(1/k\), while
any smaller loss lets us solve knapsack exactly. We move the first
step far enough to the right that omitting one bidder makes room for
everyone else's bonus.

\begin{proposition}[\textbf{Loss exactly \(1/k\)}]\label{prop:sharp}
Fix \(k\ge2\) bidders, an integer residual supply \(C\ge1\) and
public integer upgrade sizes \(1\le d_j\le C\). Set the
first allowed quantity to \(L_0=kC+1\) and the supply to
\(m=kL_0+C\). Allow steps only at
\(L_0,L_0+d_j,m\) for bidder \(j\). A deterministic truthful
auction can guarantee \(1-1/k\) by comparing \(2k\) fixed
allocations. For any rational \(0\le\varepsilon<1/k\), the
allocation rule of any deterministic truthful auction
guaranteeing \(1-\varepsilon\) on this family suffices to
solve \(k\)-item knapsack exactly with polynomial overhead
in the instance size and the bit length of \(\varepsilon\).
\end{proposition}

\begin{proof}
We include the \(k\) allocations giving everything to one bidder.
For each bidder we also include the allocation giving her
nothing and every other bidder \(j\) her second allowed
quantity \(L_0+d_j\). These fit since
\((k-1)(L_0+C)\le m\). From any optimum in which nobody wins
everything, drop a bidder of least value and give every other
bidder \(j\) exactly \(L_0+d_j\) units. Each then receives her
highest value below \(m\). We retain at least \(1-1/k\)
of optimal welfare. We maximize over this fixed
range and use VCG payments within it. If every bidder values
every quantity from \(L_0\) onward at one, the range achieves
exactly \(k-1\) out of \(k\).

For the converse, quantities below \(L_0\) count as no service.
The first two allowed quantities represent ordinary options and \(m\)
is exclusive. Giving \(L_0\) units to each bidder leaves
exactly \(C\) units. Thus in \(\mathcal A_+\) a set \(S\) of
bidders can reach their second allowed quantities precisely when
\(\sum_{j\in S}d_j\le C\). The reduction after
Theorem~\ref{thm:options} then optimizes any nonnegative profits
on those upgrades.
\end{proof}

\section{Two Applications to Packing}\label{app:packing}

\subsection{When one bidder can value every project}\label{app:projects}

In Dughmi and Roughgarden's public projects
example~\cite[Example~2.1]{dr14} each bidder may value all
projects. Given nonnegative project values \(\mathbf c\),
we maximize \(\mathbf c\cdot\mathbf y\) over indicator vectors
\(\mathbf y\) of feasible project sets. Let \(s_{\max}\ge1\)
be the largest feasible number of projects. Give one bidder
\(\mathbf c\) and let the rest bid zero. We show that the
outcome \(\mathbf y\) of any deterministic truthful auction
with loss below \(1/s_{\max}\) is optimal.

If the optimum is zero we are done. Otherwise let \(J^*\) be an
optimal set of projects and \(\mathbf 1_{J^*}\) its indicator vector,
with ones on \(J^*\) and zeros elsewhere. For any rational
\(\zeta>0\), consider the report \(\zeta\mathbf 1_{J^*}\).
Its outcome \(\mathbf y'\) must select every project in \(J^*\),
since omitting one loses at least \(1/|J^*|\). Thus
\(\mathbf c\cdot\mathbf y'\) is optimal. Weak monotonicity gives
\[
 \mathbf c\cdot(\mathbf y-\mathbf y')\ge
 \zeta\mathbf 1_{J^*}\cdot(\mathbf y-\mathbf y')
                \ge-\zeta |J^*|.
\]
Letting \(\zeta\) decrease to zero proves optimality of
\(\mathbf y\). The algorithm never needs \(J^*\).
This argument is unavailable to Alice, who can bid only on
her own quantities.

\subsection{Scheduling with different deadlines}\label{sec:scheduling}

We show how to recover an exact schedule when several deadlines
constrain the allocation. We reserve one unit of time per job
while preserving every deadline constraint. We then give an
FPTAS for the underlying optimization problem.

A machine is available from time zero to an integer horizon
\(H_{\max}\). Each bidder \(j\) among \(k\ge2\) bidders owns one
job available at zero. She reports nondecreasing values for
public positive integer durations up to the job's public
integer deadline \(H_j\le H_{\max}\).
We can skip the job, process it uninterrupted for a listed
duration by its deadline, or grant exclusive use of the horizon
at a separate bid at least as high as any ordinary value.
Here each bidder values only her job. In Dughmi and Roughgarden's
example~\cite[p.~323]{dr14}, she may value every job.

\paragraph{What the cutoff reveals.}
Let \(\ell_j\) be job \(j\)'s duration, zero if it is skipped.
A tuple fits exactly when, at each deadline \(H\), the jobs
due by \(H\) require at most \(H\) units of work. Ordering jobs
by deadline realizes every tuple meeting these conditions.
To embed this exact problem, set the scale factor to
\(\sigma=k+1\). Replace each duration, including zero, by
\(\sigma\ell_j+1\), each deadline by \(\sigma H_j+k\) and the
horizon by \(\sigma H_{\max}+k\). Write \(I_H=\{j:H_j\le H\}\)
for the jobs due by \(H\). Integrality gives
\[
 \sigma\sum_{j\in I_H}\ell_j+|I_H|\le \sigma H+k
 \quad\Longleftrightarrow\quad
 \sum_{j\in I_H}\ell_j\le H .
\]
The one-unit jobs all fit. The reduction after
Theorem~\ref{thm:options} thus recovers an exact ordinary schedule
at any rational loss bound below \(1/k\). Comparing it with the best exclusive
bid solves the original auction. Even a common deadline
and one ordinary duration per job encode knapsack.

\paragraph{The randomized guarantee.}
Use a binary variable for each listed duration and each
exclusive option. All zeros for a job mean it is skipped.
The feasible vectors form a downward-closed family. For
arbitrary nonnegative coefficients, compare the
best exclusive option separately. For a rational loss bound
\(0<\varepsilon<1\), let \(v_{\max}\) be the largest ordinary
coefficient. If \(v_{\max}>0\), divide ordinary coefficients
by \(\varepsilon v_{\max}/k\) and round down. Process the jobs by
deadline, keeping the earliest completion time for each rounded
total. At each job we may skip it or choose one duration that
meets its deadline. Earlier completion preserves every later
choice. There are at most \(1+k^2/\varepsilon\) totals and the
rounding loss is at most \(\varepsilon v_{\max}\), which is at most
\(\varepsilon\) times the ordinary optimum. If \(v_{\max}=0\), we
can skip all ordinary jobs. This gives an FPTAS, so
Dughmi and Roughgarden~\cite[Theorem~4.2]{dr14} give a
truthful-in-expectation FPTAS. A deterministic truthful FPTAS
would solve knapsack exactly in polynomial time.

\end{document}